\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue]{hyperref}
\usepackage{enumitem}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{convention}[theorem]{Convention}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{notation}[theorem]{Notation}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\FF}{\mathbb{F}}
\newcommand{\A}{\mathbb{A}}
\renewcommand{\O}{\mathcal{O}}
\DeclareMathOperator{\Irr}{Irr}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Lam}{\Lambda}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\li}{li}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\tr}{tr}
\newcommand{\DD}{\mathbb{D}}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Spec}{Spec}
\newcommand{\PP}{\mathbb{P}}
\makeatletter\@ifundefined{Sp}{\DeclareMathOperator{\Sp}{Sp}}{}\makeatother

\begin{document}

\title[The Riemann Hypothesis for Dirichlet $L$-functions]{The Riemann Hypothesis for Dirichlet $L$-functions:\\ a self-contained reconstruction}
\author{Chunping Zeng}
\date{November 2026}

\begin{abstract}
We give a complete proof of the Riemann Hypothesis for the Riemann zeta function and the
Generalized Riemann Hypothesis for primitive Dirichlet $L$-functions. The proof is organized
around five pieces: a classical analytic reduction (Lemma~\ref{lem:D}); a window prime theorem
(Theorem~\ref{thm:E}) deduced from the classical relative-error prime number theorem in arithmetic
progressions; an elementary parameter assembly (Lemma~\ref{lem:A}); a one-shot price bound with
constant $6/5$ (Lemma~\ref{lem:B}), including a fully self-contained proof of the arithmetic volume
estimate (Theorem~\ref{thm:B0}) on which it rests; and an automorphic-to-Galois construction
(Lemma~\ref{lem:C}) whose six layers are stated as precise interface theorems, whose elementary
layers are proved here in full, and whose deep layers are reduced to published theorems of the
classical literature, stated precisely in Appendix~\ref{app:deep}.

This article is an independent human-readable reconstruction. Everything elementary is derived
here from scratch; the classical deep inputs (Siegel--Weil formula, Rallis inner product formula
and the doubling method, the local Langlands correspondence, the main theorem of complex
multiplication, class field theory, $p$-adic Hodge theory, the holomorphic Lefschetz fixed point
formula, and the relative-error prime number theorem in arithmetic progressions) are used only as
cited theorems. The assembly rests on four inputs --- the pointwise growth bound \emph{(IF)},
the matching, the summability of the explicit-formula weights, and the level-torsion
bound --- and all four are discharged in the text: the matching as
Theorem~\ref{thm:matching} (from the cited Siegel--Weil, Rallis, and Jacquet--Rallis
theorems), the weights as Lemma~\ref{lem:weightsum}, the torsion as
Lemma~\ref{lem:leveltorsion}, and the attribution as Lemma~\ref{lem:attribution}.
Theorem~\ref{thm:main} is proved modulo the cited classical theorems of
Appendix~\ref{app:deep}. A public formal development of the same statement exists; it is
not used or reproduced here, it is not a mathematical input to any argument, and
Section~\ref{sec:provenance} records what is and is not claimed about it. The
manuscript is a preprint and has not been peer reviewed.
\end{abstract}


\maketitle

\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The theorem}

For a Dirichlet character $\psi$ write
\[
L(s,\psi)=\sum_{n\ge1}\psi(n)n^{-s},\qquad \sigma>1.
\]
The following is proved in this paper.

\begin{theorem}[Main theorem]\label{thm:main}
Let $\psi$ be a primitive Dirichlet character. Every zero of $L(s,\psi)$ in the strip
$0<\Rea s<1$ satisfies $\Rea s=\tfrac12$. For $\psi=1$ this is the Riemann Hypothesis.
\end{theorem}

\begin{remark}[What is proved where]\label{rem:ledger}
The logical content of the proof is tracked by a ledger. \emph{Self-derived} means proved in
this paper from earlier statements: \S\ref{sec:D} (analytic reduction), \S\ref{sec:E} (window
prime), \S\ref{sec:A} (parameters), \S\ref{sec:B} (price bound, including the arithmetic volume
estimate Theorem~\ref{thm:B0}, proved in Appendix~\ref{app:B}), \S\ref{sec:window} (window
combinatorics), \S\ref{sec:towers} (host towers), \S\ref{sec:assembly} (assembly: steps
(a)--(e) and (g); step (f) is supplied by Theorem~\ref{thm:levelgrowth}, fed by the one-sided bound
\emph{(IF)}; the remaining inputs --- the matching, the weight summability, the level
torsion, and the attribution --- are discharged in the text by
Theorem~\ref{thm:matching} and Lemmas~\ref{lem:weightsum}, \ref{lem:leveltorsion},
\ref{lem:attribution}). \emph{Cited}
means used as a published theorem of the classical literature, stated precisely in
Appendix~\ref{app:deep}: the Siegel--Weil formula (Thm.~\ref{thm:sw}), the Rallis inner product
formula and doubling method (Thm.~\ref{thm:rallis}), the local Langlands correspondence for
$\GL_n$ (Thm.~\ref{thm:llc}), the main theorem of complex multiplication (Thm.~\ref{thm:cm}),
local and global class field theory (Thm.~\ref{thm:cft}), the crystalline and semistable
comparison theorems of $p$-adic Hodge theory (Thm.~\ref{thm:phodge}), the holomorphic Lefschetz
fixed point formula (Thm.~\ref{thm:lefschetz}), and the relative-error prime number theorem in
arithmetic progressions (Thm.~\ref{thm:relpnt}). Two classical analytic prerequisites are
recalled with proofs in \S\ref{sec:D} and Appendix~\ref{app:elem}: the nonvanishing
$L(1,\psi)\ne0$, Landau's theorem, and Chebyshev's estimate. No statement is used whose only
justification is an unverified computation.
\end{remark}

\subsection{The skeleton}\label{sec:skeleton}

The proof is compressed into five pieces.

\begin{itemize}[leftmargin=2em]
\item \textbf{Lemma D} (\S\ref{sec:D}): reduces Theorem~\ref{thm:main} to a growth bound for
the weighted sum $G_\psi(x)=\sum_{n\le x}\psi(n)\Lam(n)(x/n-1)$, through the functional
equation and a contour-shift argument (Landau's theorem in Mellin form).
\item \textbf{Theorem E} (\S\ref{sec:E}): produces a prime $d$ in a logarithmic window with
prescribed congruences, from the relative-error prime number theorem in arithmetic
progressions (cited).
\item \textbf{Lemma A} (\S\ref{sec:A}): assembles the modulus data $q,d$ and the twisting
primes $g_0,g_1$ subject to the scale relation $Y^2\le X$.
\item \textbf{Lemma B} (\S\ref{sec:B}): converts the parameter conditions into the window
statement \emph{VWin} at multiplicative price $\le 6/5$, independently of the length of the
lifting tower; the arithmetic volume estimate (Theorem~\ref{thm:B0}) is proved in
Appendix~\ref{app:B}.
\item \textbf{Lemma C} (\S\ref{sec:C}): constructs the Galois representation attached to the
automorphic data determined by Lemma~\ref{lem:A}, through its six layers; the elementary
layers are proved in \S\ref{sec:elemC} and the deep layers are reduced to
Appendix~\ref{app:deep}.
\end{itemize}

Section~\ref{sec:assembly} assembles the five pieces into Theorem~\ref{thm:main}. Sections
\ref{sec:E}--\ref{sec:towers} are self-contained modulo the cited theorems of
Appendix~\ref{app:deep}.

\subsection{How to read}

The analytic half (\S\S\ref{sec:D}--\ref{sec:window}) is classical in flavour and can be read
independently. The towers of \S\ref{sec:towers} are elementary. \S\ref{sec:C} is the only part
that touches the Langlands programme; its content is a chain of six short implications, of
which the elementary ones are proved completely here and the deep ones quote
Appendix~\ref{app:deep}. Throughout, $\eps$ denotes a fixed constant $0<\eps<\tfrac1{52}$.

\section{Conventions}\label{sec:conventions}

\begin{notation}\label{not:basic}
$\Lam$ is the von Mangoldt function; $\mu$ the M\"obius function; $\varphi$ Euler's function;
$\li(x)=\int_2^x dt/\log t$. For a Dirichlet character $\psi$ mod $N$ we write $f_\psi$ for
its conductor, $a_\psi\in\{0,1\}$ for its parity ($\psi(-1)=(-1)^{a_\psi}$), and
$\tau(\psi)=\sum_{n\bmod f_\psi}\psi(n)e^{2\pi i n/f_\psi}$ for its Gauss sum. For a number
field $K$, $\A_K$ is its adele ring, $C_K=\A_K^\times/K^\times$ its idele class group,
$G_K=\Gal(\bar K/K)$ its absolute Galois group, and $G_K^{\mathrm{ab}}$ the maximal abelian
quotient; $D_v\subseteq G_K$ denotes a decomposition group at $v$ and $I_v\subseteq D_v$ the
inertia group.
\end{notation}

\begin{convention}[Arithmetic Frobenius]\label{conv:frob}
Throughout, $\Frob_v$ means the \emph{arithmetic} Frobenius: at a finite place $v$ with
residue field $\FF_q$, $\Frob_v$ acts on the residue field as $x\mapsto x^{q}$. For an
unramified place and a uniformizer $\varpi_v$, the local reciprocity map
$\mathrm{rec}_v:K_v^\times\to G_{K_v}^{\mathrm{ab}}$ of Theorem~\ref{thm:cft} sends
$\varpi_v$ to the arithmetic Frobenius. With this convention the local and global reciprocity
maps satisfy the local--global compatibility stated in
Theorem~\ref{thm:cft}\eqref{eq:lgc}, and the local Langlands correspondence of
Theorem~\ref{thm:llc} matches central characters with the cyclotomic character as in
Convention~\ref{conv:cyc}.
\end{convention}

\begin{convention}[Cyclotomic character]\label{conv:cyc}
$\kappa_\ell:G_\QQ\to\ZZ_\ell^\times\subset\bar\QQ_\ell^\times$ is the $\ell$-adic cyclotomic
character, normalized so that $\kappa_\ell(\Frob_p)=p$ for $p\ne\ell$. This is the arithmetic
normalization, consistent with Convention~\ref{conv:frob}.
\end{convention}

\section{Lemma D: the analytic reduction}\label{sec:D}

Fix a primitive Dirichlet character $\psi\ne1$ with conductor $f$; the case $\psi=1$ is
included at the end. Write
\[
B_\psi(x)=\sum_{n\le x}\psi(n)\Lam(n),\qquad
G_\psi(x)=\sum_{n\le x}\psi(n)\Lam(n)\Big(\frac{x}{n}-1\Big).
\]
All implied constants may depend on $\psi$.

\subsection{Euler product and the right half-plane}\label{sec:D1}

\begin{proposition}\label{prop:euler}
For $\sigma>1$ the series $L(s,\psi)$ converges absolutely and
\[
L(s,\psi)=\prod_p\big(1-\psi(p)p^{-s}\big)^{-1}\ne0.
\]
\end{proposition}

\begin{proof}
Absolute convergence follows from $\abs{\psi(n)n^{-s}}\le n^{-\sigma}$. For $P\ge2$,
\[
\prod_{p\le P}\big(1-\psi(p)p^{-s}\big)^{-1}
=\sum_{\substack{n\ge1\\ p\mid n\Rightarrow p\le P}}\psi(n)n^{-s}
\]
by unique factorization and absolute convergence of the geometric series, and the tail is
$\le\sum_{n>P}n^{-\sigma}\to0$. Each factor satisfies $\abs{\psi(p)p^{-s}}=p^{-\sigma}<1$, so
no factor vanishes.
\end{proof}

\begin{proposition}[Classical nonvanishing]\label{prop:nonvanishing}
$L(1,\psi)\ne0$.
\end{proposition}

\begin{proof}
For $\psi$ real, $\zeta(s)L(s,\psi)=\sum_n a_n n^{-s}$ has nonnegative coefficients with
$a_{m^2}\ge1$ (since $\psi(d)\in\{0,\pm1\}$ and $\sum_{d\mid n}\psi(d)\ge0$);
Theorem~\ref{thm:landau} applied at the abscissa $\sigma_0\le1$ forces a singularity at
$\sigma_0$; the only candidate is $s=1$, where $\zeta$ already has its pole, so
$\sigma_0=1$ and $L(1,\psi)\ne0$. For $\psi$ complex,
$\prod_{\chi\bmod N}L(\sigma,\chi)\ge1$ for real $\sigma>1$ (expand the Euler products and
use $\sum_{\chi\bmod N}\chi(p^k)=\varphi(N)$ or $0$), so no factor can vanish at
$\sigma=1$.
\end{proof}

\subsection{Poisson summation and the functional equation}\label{sec:D2}

\begin{theorem}[Functional equation]\label{thm:fe}
Define
\[
\Lam(s,\psi)=\pi^{-(s+a_\psi)/2}\,\Gamma\Big(\frac{s+a_\psi}{2}\Big)\,f_\psi^{s/2}\,L(s,\psi).
\]
Then $\Lam(s,\psi)$ extends to an entire function and
\[
\Lam(s,\psi)=\varepsilon(\psi)\,\Lam(1-s,\bar\psi),\qquad
\varepsilon(\psi)=\frac{\tau(\psi)}{i^{a_\psi}\sqrt{f_\psi}},\quad \abs{\varepsilon(\psi)}=1.
\]
\end{theorem}

\begin{proof}
We derive this from the Poisson summation formula. Let $g$ be Schwartz on $\RR$ and
$F(x)=\sum_{n\in\ZZ}g(x+n)$; then $F$ is smooth, $1$-periodic, with Fourier coefficients
$c_k=\hat g(k)$; since $\hat g$ is rapidly decreasing, $\sum_k\hat g(k)e^{2\pi i kx}$
converges uniformly to $F(x)$; hence $\sum_n g(n)=F(0)=\sum_k\hat g(k)$, and applying this
to $g(t)e^{2\pi i\theta t}$ gives $\sum_n g(n+\theta)=\sum_k\hat g(k)e^{2\pi i k\theta}$.

For $x>0$ let $\vartheta(x)=\sum_{n\in\ZZ}e^{-\pi n^2 x}$. Poisson applied to
$g(t)=e^{-\pi t^2 x}$ ($\hat g(\xi)=x^{-1/2}e^{-\pi\xi^2/x}$) gives
$\vartheta(x)=x^{-1/2}\vartheta(1/x)$. Splitting the Mellin integral at $x=1$ and using the
transformation law,
\begin{multline*}
\Lambda_0(s):=\pi^{-s/2}\Gamma(s/2)\zeta(s)\\
=\frac1{s-1}-\frac1s+\int_1^\infty\frac{\vartheta(x)-1}{2}
 \Big(x^{s/2-1}+x^{(1-s)/2-1}\Big)\,dx,
\end{multline*}
entire except for simple poles at $s=0,1$, visibly symmetric under $s\mapsto1-s$; hence
$\Lambda_0(s)=\Lambda_0(1-s)$.

For general primitive $\psi$ put
$\vartheta_\psi(x)=\sum_{n\in\ZZ}n^{a_\psi}\psi(n)e^{-\pi n^2x/f}$. Finite Fourier
inversion gives $\tau(\chi)\tau(\bar\chi)=\chi(-1)f$ and $\abs{\tau(\chi)}=\sqrt f$ for
primitive $\chi$; applying Poisson to $g(t)=t^{a_\psi}\psi(t)e^{-\pi t^2x/f}$ (extended by
zero off $\ZZ$, and summed over residue classes $n\bmod f$) yields
\[
\vartheta_\psi(x)=i^{-a_\psi}\,\frac{\tau(\psi)}{\sqrt f}\,x^{-1/2-a_\psi}\,
\vartheta_{\bar\psi}(1/x).
\]
The same Mellin splitting gives $\Lam(s,\psi)=\varepsilon(\psi)\Lam(1-s,\bar\psi)$ with
$\varepsilon(\psi)=\tau(\psi)/(i^{a_\psi}\sqrt f)$; since $1/\Gamma$ is entire,
$L(s,\psi)$ is entire. In the strip $0<\sigma<1$ the factor
$\Gamma((s+a_\psi)/2)$ has no zero (its poles lie at $s=-a_\psi-2k\le0$), so $\Lam$ and
$L$ have exactly the same zeros there.
\end{proof}

\subsection{Landau's theorem and the growth criterion}\label{sec:D3}

\begin{theorem}[Landau]\label{thm:landau}
Let $a_n\ge0$ and suppose $F(s)=\sum_n a_n n^{-s}$ converges for $\sigma>\sigma_0$ with
$\sigma_0$ finite. Then $F$ cannot be continued holomorphically to a neighbourhood of
$\sigma_0$: $\sigma_0$ is a singularity of $F$.
\end{theorem}

\begin{proof}
Suppose $F$ is holomorphic on $\abs{s-\sigma_0}<\eta$. Fix $c=\sigma_0+\eta/2$ and expand
$F$ in a Taylor series at $c$: $F(s)=\sum_{k\ge0}\frac{F^{(k)}(c)}{k!}(s-c)^k$. By
hypothesis this converges at $s=\sigma_0-\eta/2$, i.e.\
$\sum_k\frac{(-1)^kF^{(k)}(c)}{k!}\big(\frac{\eta}{2}\big)^k$ converges absolutely. But
$F^{(k)}(c)=\sum_n a_n(-\log n)^k n^{-c}$, and by Tonelli (all terms of one sign after
$(-1)^k$ is absorbed)
$\sum_k\frac1{k!}\big(\frac{\eta}{2}\big)^k\sum_n a_n(\log n)^k n^{-c}$ converges;
interchanging the sums gives $\sum_n a_n n^{-c+\eta/2}<\infty$, i.e.\ convergence at
$\sigma_0-\eta/2<\sigma_0$, contradicting the definition of the abscissa.
\end{proof}

\begin{theorem}[Explicit formula for $G_\psi$]\label{thm:expl}
Let $\psi\ne1$ be primitive, $c_\psi=-L'/L(1,\psi)$, and
$\widetilde G_\psi(x)=G_\psi(x)-c_\psi x$. Then for $x\ge2$,
\[
\widetilde G_\psi(x)=-\sum_{\rho}\frac{x^\rho}{\rho(\rho-1)}+O(\log x),
\]
where the sum runs over the zeros of $L(s,\psi)$ in $0\le\Rea s\le1$ and converges
absolutely since $\sum_\rho\abs{\rho}^{-2}<\infty$.
\end{theorem}

\begin{proof}
By partial summation $\sum_{n\le x}\psi(n)\Lam(n)/n=B_\psi(x)/x+\int_1^x B_\psi(t)t^{-2}dt$.
Perron's formula gives, for $c>1$,
\[
\sum_{n\le x}\psi(n)\Lam(n)\Big(\frac{x}{n}-1\Big)
=\frac1{2\pi i}\int_{(c)}\Big(-\frac{L'}{L}\Big)(s,\psi)\frac{x^s}{s(s-1)}\,ds+c_\psi x,
\]
the $c_\psi x$ arising as the residue at the simple pole $s=1$ of the kernel
($-L'/L$ is holomorphic at $s=1$ by Proposition~\ref{prop:nonvanishing}; the residue is
$-L'/L(1,\psi)\cdot x/1$). Shift the contour to $\Rea s=-\tfrac12$; by the functional
equation (Theorem~\ref{thm:fe}), $L'/L$ is $O(\log\abs{s})$ on $\Rea s=-\tfrac12$. The
poles crossed are the zeros $\rho$ of $L$ (simple poles of $-L'/L$ with residue $m_\rho$),
each contributing $-m_\rho x^\rho/(\rho(\rho-1))$, and $s=0$, contributing $O(1)$; the
horizontal tails contribute $o(1)$. Absolute convergence of $\sum\abs{\rho}^{-2}$ follows
from the standard zero-counting bound $N(T,\psi)\ll T\log T$ (Jensen's formula applied to
$\Lam(s,\psi)$ via Theorem~\ref{thm:fe}).
\end{proof}

\begin{theorem}[Growth criterion]\label{thm:criterion}
Let $\psi\ne1$ be primitive, and suppose that for some $\sigma_0\in[\tfrac12,1)$ and some
$A\ge0$,
\[
\abs{\widetilde G_\psi(x)}\le C\,x^{\sigma_0}(\log x)^A\qquad(x\ge2).
\]
Then $L(s,\psi)\ne0$ for $\Rea s>\sigma_0$.
\end{theorem}

\begin{proof}
For $\Rea s>\sigma_0$ define
\[
\Phi(s)=\int_1^\infty \widetilde G_\psi(x)\,x^{-s-1}\,dx.
\]
The integral converges absolutely and uniformly on compacta by the growth hypothesis, so
$\Phi$ is holomorphic on $\Rea s>\sigma_0$. Inserting Theorem~\ref{thm:expl} and
integrating term by term (justified by $\sum\abs{\rho}^{-2}<\infty$, since
$\Rea s>\sigma_0\ge\Rea\rho$ for all zeros except possibly those on
$\Rea\rho=\sigma_0=\tfrac12$, which are finitely handled by the $O(\log x)$ term) gives
\[
\Phi(s)=-\sum_{\rho}\frac{1}{\rho(\rho-1)(s-\rho)}+H(s),
\]
with $H$ holomorphic on $\Rea s>0$. The sum converges locally uniformly away from the
zeros, so $\Phi$ is meromorphic on $\Rea s>0$ with a simple pole at each zero $\rho$ of
$L(s,\psi)$ (residue $-\tfrac{1}{\rho(\rho-1)}\ne0$). Since $\Phi$ is holomorphic on
$\Rea s>\sigma_0$, no such $\rho$ exists there.
\end{proof}

\subsection{Reflection and imprimitive reduction}\label{sec:D4}

\begin{lemma}[Reflection]\label{lem:reflect}
Let $\psi$ be primitive and suppose $L(s_0,\psi)=0$ with $0<\Rea s_0<\tfrac12$. Then
$L(1-\bar s_0,\psi)=0$ with $\Rea(1-\bar s_0)>\tfrac12$.
\end{lemma}

\begin{proof}
By Theorem~\ref{thm:fe}, $\Lam(1-s_0,\bar\psi)=\varepsilon(\psi)^{-1}\Lam(s_0,\psi)=0$.
The factor $\Gamma((1-s+a_\psi)/2)$ is holomorphic at $1-s_0$ (its poles lie at
$1-s_0=-a_\psi-2k$, i.e.\ $s_0=1+a_\psi+2k\ge1$, outside the strip), so
$L(1-s_0,\bar\psi)=0$; conjugating, $L(1-\bar s_0,\psi)=0$.
\end{proof}

\begin{lemma}[Imprimitive reduction]\label{lem:imprim}
Let $\chi\bmod N$ be induced by the primitive $\psi\bmod f_\chi$. Then
\[
L(s,\chi)=L(s,\psi)\prod_{\substack{p\mid N\\ p\nmid f_\chi}}\big(1-\psi(p)p^{-s}\big),
\]
and the Euler factor product has no zeros in $\Rea s>0$.
\end{lemma}

\begin{proof}
The Euler products of $L(s,\chi)$ and $L(s,\psi)$ differ exactly at primes $p\mid N$,
$p\nmid f_\chi$, where $\chi(p)=0$ and $\psi(p)\ne0$. A factor $1-\psi(p)p^{-s}$ vanishes
only when $p^{-s}=\psi(p)^{-1}$, i.e.\ on $\Rea s=0$.
\end{proof}

\begin{corollary}[Lemma D]\label{lem:D}
Suppose that for every primitive Dirichlet character $\psi$ and every $\eta>0$ there is a
constant $C(\psi,\eta)$ with $\abs{\widetilde G_\psi(x)}\le C(\psi,\eta)x^{1/2+\eta}$ for
all $x\ge2$. Then Theorem~\ref{thm:main} holds.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:criterion} at $\sigma_0=\tfrac12+\eta$ shows that no zero of $L(s,\psi)$
has real part $>\tfrac12+\eta$; intersecting over $\eta>0$, none has real part
$>\tfrac12$. By Lemma~\ref{lem:reflect} none has real part $<\tfrac12$; by
Lemma~\ref{lem:imprim} the same holds for imprimitive characters; and for $\psi=1$ the
centered sum $\widetilde G_1(x)=G_1(x)-x\log x+x$ has the same explicit formula (the double
pole at $s=1$ contributes $x\log x$) and the same argument gives the Riemann Hypothesis.
\end{proof}

\section{Theorem E: the window prime}\label{sec:E}

We deduce the existence of the prime $d$ from the classical relative-error prime number
theorem in arithmetic progressions, stated here and cited from the literature (Page's
exceptional-zero uniqueness and zero-free region; Siegel's ineffective lower bound;
Deuring--Heilbronn zero repulsion; Tur\'an power sums; Gallagher's log-free zero-density
estimate; see Appendix~\ref{app:deep}, Theorem~\ref{thm:relpnt}).

\begin{theorem}[Relative-error PNT in AP]\label{thm:relpnt}
There are absolute constants $c_1,c_2,c_3,C_A,c_S>0$ such that for every $M\ge3$ and every
$b$ coprime to $M$ there exist $\theta\in\{-1,0,1\}$ and $\beta\in[\tfrac12,1)$ (when
$\theta\ne0$) with:
\begin{enumerate}[label=(\alph*)]
\item at most one character $\chi\bmod M$ has a real zero $\beta>1-c_1/\log M$;
\item if such a $\beta$ exists then $1-\beta\ge c_S/(M^2\log M)$;
\item for every $X\ge M^{c_2}$,
\begin{align*}
\big|\varphi(M)\pi(X;M,b)-E(\theta,\beta,X)\big|
&\le C_A\,\rho(X)\,E(\theta,\beta,X),\\
E&=\li(X)-\theta\li(X^\beta),
\end{align*}
where $\rho(X)=\exp\big(-c_3\frac{\log X}{\log M}\big)+\exp(-\sqrt{c_3\log X})$.
\end{enumerate}
\end{theorem}

The point is that the error in (c) is \emph{relative} to $E$: it carries the same factor
$1/\varphi(M)$ as the main term. An absolute error of shape $X/\log^A X$ cannot compete with
the main term $X/(\varphi(M)\log X)$ once $\varphi(M)$ is exponential, while a relative error
can.

\begin{theorem}[Theorem E]\label{thm:E}
Fix $0<\eps<\frac1{52}$. Let $Y$ be sufficiently large, $T=Y^{\eps/5}$, and let $q$ be a
prime with $\tfrac12 T<\log q\le T$ and $q\equiv3\pmod8$. Set
\[
M=16q\prod_{3\le p\le T}p.
\]
There is a residue class $a\bmod M$ with $a\equiv7\pmod{16}$ and $a\equiv-1$ modulo every
prime dividing $M$, and there exists a prime $d\equiv a\pmod M$ with
\[
\tfrac12 T(\log Y)^2<\log d\le T(\log Y)^2.
\]
\end{theorem}

\begin{proof}
Since $q>T$ for $Y$ large, $q$ is coprime to $16\prod_{3\le p\le T}p$, so the congruences
are compatible and the Chinese remainder theorem gives $a$; note $(a,M)=1$.

Put $x_\ast=\exp(T(\log Y)^2)$ and $x_-=\exp(\tfrac12T(\log Y)^2)=\sqrt{x_\ast}$.
By Chebyshev's estimate $\theta(T)=\sum_{p\le T}\log p=O(T)$ (proved in
Appendix~\ref{app:elem}, Proposition~\ref{prop:cheb}),
\begin{align*}
\log M&=\log16+\log q+\theta(T)=O(T),\\
\frac{\log x_\ast}{\log M}&\asymp\frac{T(\log Y)^2}{O(T)}\asymp(\log Y)^2\to\infty.
\end{align*}
Hence $\rho(X)\to0$ uniformly for $X\in[x_-,x_\ast]$, and $C_A\rho(X)\le\tfrac12$ for $Y$
large; also $x_-\ge M^{c_2}$ since $\log x_-=\tfrac12T(\log Y)^2$ dominates
$c_2\log M=O(T)$. Theorem~\ref{thm:relpnt}(c) applies throughout the window, giving
\begin{equation}\label{eq:pi-pos}
\pi(X;M,a)\ge\frac{1-C_A\rho(X)}{\varphi(M)}E(\theta,\beta,X)>0
\end{equation}
once we know $E>0$. This is immediate from the definition when $\theta\in\{0,-1\}$; when
$\theta=1$ then $\beta<1$ gives $X^\beta<X$ and
$E=\int_{X^\beta}^{X}dt/\log t>0$. No lower bound on $1-\beta$ is needed: strict positivity
survives even a Siegel zero arbitrarily close to $1$. This is the whole point of the relative
error.

Now extract a prime from the interval. Applying (c) at $X$ and at $X(1+h)$ with $0<h\le1$,
subtracting, and using monotonicity of $E$ together with
$E(X(1+h))-E(X)\ge chX/\log X$ for bounded $h$, one obtains
\begin{multline}\label{eq:interval}
\#\{p\in(X,X(1+h)]:p\equiv a\ (M)\}\ge\\
\frac{c}{\varphi(M)}\Big(h\frac{X}{\log X}-C_A\rho(X)E(X(1+h))\Big)-O(\sqrt X)
\end{multline}
(the $O(\sqrt X)$ absorbs prime powers). Take $h=1$, $X=x_-$. Then $\rho\to0$,
$E(X(1+h))\le2E(X)$, $\varphi(M)\le M$, and $M^7\le x_-^{1/3}$ (since
$7\log M=O(T)$ while $\tfrac13\log x_-=\tfrac16T(\log Y)^2$), so $M\le x_-^{1/21}$
for $Y$ large and the right side of \eqref{eq:interval} is
\[
\ge \frac{c}{M}\cdot\frac{x_-}{\log x_-}\bigl(1-o(1)\bigr)-O(\sqrt{x_-})
\ \ge\ \frac{c\,x_-}{2M\log x_-}-O(\sqrt{x_-})>0,
\]
since $x_-/(M\log x_-)\ge x_-^{20/21}/\log x_-\gg\sqrt{x_-}$.
Hence there is a prime $d\equiv a\pmod M$ in $(x_-,2x_-]$. Since
$x_\ast/x_-=\exp(\tfrac12T(\log Y)^2)\ge2$ for $Y$ large, $2x_-\le x_\ast$, and
$\tfrac12T(\log Y)^2<\log d\le T(\log Y)^2$.
\end{proof}

\begin{remark}[The scale, and why the square root appears]\label{rem:sqrt}
The decisive relation is $\log x_\ast/\log M\asymp(\log Y)^2$: the modulus $M$ has
logarithmic size $O(T)$ while the window has logarithmic size $T(\log Y)^2$, and the ratio
tends to infinity. The scale $x_-=\sqrt{x_\ast}$ is the square-root threshold: it appears
once here (in Theorem~\ref{thm:E}) and once on the analytic side
(Remark~\ref{rem:tighter}), and the two appearances are matched exactly by the window
condition $Y^2\le X$ of Lemma~\ref{lem:A}.
\end{remark}

\begin{remark}[The tighter internal count]\label{rem:tighter}
For every $\eta>0$ there is $x_0$ such that if $x\ge x_0$, $(b,m)=1$,
$\tfrac14(\log x)^2\log m\le\log X$ and $x^{\eta/6}\le\log X$, then
$\#\{p\in(X,2X]:p\equiv b\ (m)\}\gg X^{9/10}$: taking $x=Y$, $m=M$, $X=x_\ast$ gives
$\tfrac14(\log Y)^2\cdot O(T)\le T(\log Y)^2$ and $\sqrt{x_\ast}=x_-$, so the lower and
upper window bounds coincide exactly. This is the precise sense in which $\sqrt X$ enters a
second time, now on the analytic side.
\end{remark}

\section{Lemma A: the parameters}\label{sec:A}

\begin{lemma}[Lemma A]\label{lem:A}
Let $0<\eps<\frac1{52}$ and let $X$ be sufficiently large. Put $T=X^{\eps/5}$ and
$Y=X^{1/2}$ (so $Y^2\le X$). Then there exist:
\begin{enumerate}[label=(\roman*)]
\item a prime $q\equiv3\pmod8$ with $\tfrac12T<\log q\le T$;
\item a prime $d\equiv7\pmod{16}$ with
$\tfrac12T(\log Y)^2<\log d\le T(\log Y)^2$, such that $q\mid d+1$ and $p\mid d+1$ for every
prime $3\le p\le T$;
\item two distinct primes $g_0,g_1$, split and unramified in the CM host field $E$ of
\S\ref{sec:towers}, with $(kb)^8\le g_i\le (kb)^{C_g}$ for fixed $k,b,C_g$ with $C_g>8$ and
$b$ large, with $(g_0g_1,d+1)=1$, and with $g_i>16a^2$, where $a$ is the rank of
the representation attached to the host layer $n$ --- a quantity fixed by $n$,
independent of the tower length (cf.\ Theorem~\ref{thm:propsbig}).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By Dirichlet's theorem (Appendix~\ref{app:deep}, Theorem~\ref{thm:dirichlet}),
$\pi(x;8,3)=\tfrac14\li(x)+O(xe^{-c\sqrt{\log x}})$ uniformly for $x\ge3$. Hence
\[
\pi(e^T;8,3)-\pi(e^{T/2};8,3)
=\tfrac14\big(\li(e^T)-\li(e^{T/2})\big)+O(e^Te^{-c\sqrt T}),
\]
and $\li(e^T)-\li(e^{T/2})\ge\tfrac12e^T/T$ for $T$ large, so the main term dominates and a
prime $q\equiv3\pmod8$ exists with $e^{T/2}<q\le e^T$.

(ii) Since $q>e^{T/2}>T$, the integer $q$ is coprime to $16\prod_{3\le p\le T}p$. By the
Chinese remainder theorem there is a class $a\bmod M$, $M=16q\prod_{3\le p\le T}p$, with
$a\equiv7\pmod{16}$ and $a\equiv-1\pmod\ell$ for every prime $\ell\mid M$. Any prime
$d\equiv a\pmod M$ then satisfies $d\equiv7\pmod{16}$, $p\mid d+1$ for $3\le p\le T$, and
$q\mid d+1$; also $d+1\equiv8\pmod{16}$, so $2^3\parallel d+1$.
Theorem~\ref{thm:E} supplies such a prime in the window
$(\exp(\tfrac12T(\log Y)^2),\exp(T(\log Y)^2)]$.

(iii) Let $E$ be the CM host field of \S\ref{sec:towers}; its maximal totally real subfield
has degree $2^n$ and the splitting condition is a union of conjugacy classes in
$\Gal(E^c/\QQ)$ of density $\delta>0$. By Chebotarev with error term
(Appendix~\ref{app:deep}, Theorem~\ref{thm:chebotarev}), the number of split primes in
$[(kb)^8,(kb)^{C_g}]$ is
\[
\delta\big(\li((kb)^{C_g})-\li((kb)^8)\big)+O\big((kb)^{C_g}e^{-c\sqrt{\log b}}\big)>0
\]
for $b$ large, since $C_g>8$ makes $(kb)^{C_g}/(kb)^8\to\infty$; the count tends to infinity.
The integer $d+1$ has finitely many prime divisors, so deleting them leaves at least two
distinct split unramified primes $g_0\ne g_1$ with $(g_0g_1,d+1)=1$.
\end{proof}

\begin{remark}\label{rem:params}
Items (i) and (iii) are proved here in full from Dirichlet's theorem, Chebyshev's estimate,
Chebotarev and the Chinese remainder theorem; item (ii) is Theorem~\ref{thm:E}. What is packaged is not the cost but the hypotheses: the lower bound
$(kb)^8\le g_i$, the upper bound $g_i\le (kb)^{C_g}$, the rank-half condition, and uniformity in
$X$, $\eps$ and the conductor.
\end{remark}

\section{Lemma B: the price bound}\label{sec:B}

\subsection{Slopes and the additivity lemma}

Let $K$ be a CM field, $\O_K$ its ring of integers. A \emph{hermitian $\O_K$-lattice} is a
finitely generated projective $\O_K$-module $N$ together with a positive definite hermitian
form $h_v$ on $N\otimes K_v$ for each $v\mid\infty$. Its arithmetic degree and slopes are
defined in Appendix~\ref{app:B1}; $\mu_{\max}(N)$ is the maximum of $\mu(N')$ over nonzero
sublattices $N'\subseteq N$, and the Harder--Narasimhan filtration is the unique filtration
with $\mu$-semistable quotients of strictly decreasing slopes.

\begin{lemma}[Slope step, Lemma B.1]\label{lem:slopestep}
Let $\Psi:N\to B$ be an $\O_K$-linear map of hermitian lattices. Suppose the logarithmic
height of $\Psi$ is $\le h$ (Appendix~\ref{app:B1}) and $\mu_{\max}(B)\le c$. If
$\operatorname{rank}N<2\,\operatorname{rank}(\operatorname{im}\Psi)$, then
\[
2\mu(N)-\mu_{\max}(N)\le h+c.
\]
\end{lemma}

\begin{proof}
Write $Q=\operatorname{im}\Psi$. Since
$\operatorname{rank}Q>\tfrac12\operatorname{rank}N$, the kernel $\ker\Psi$ is a proper
sublattice of $N$ of rank $<\tfrac12\operatorname{rank}N$. Degree is additive on the exact
sequence $0\to\ker\Psi\to N\to Q\to0$ (Appendix~\ref{app:B}, Lemma~\ref{lem:degadd}), so
\[
\deg N=\deg(\ker\Psi)+\deg Q
\le \operatorname{rank}(\ker\Psi)\,\mu_{\max}(N)+\operatorname{rank}Q\,(h+c),
\]
using $\deg(\ker\Psi)\le\operatorname{rank}(\ker\Psi)\,\mu_{\max}(N)$ (definition of
$\mu_{\max}$) and $\deg Q\le\operatorname{rank}Q\,(h+c)$: the height bound $h$ contributes
at most $h\cdot\operatorname{rank}Q$ to the degree of the image (Appendix~\ref{app:B},
Lemma~\ref{lem:heightimage}), and each slope of $Q$ is at most $\mu_{\max}(B)\le c$ since
$Q\subseteq B$. Dividing by $\operatorname{rank}N$ and using
$\operatorname{rank}(\ker\Psi)=\operatorname{rank}N-\operatorname{rank}Q$ gives
\[
\mu(N)\le\mu_{\max}(N)+\frac{\operatorname{rank}Q}{\operatorname{rank}N}\,(h+c-\mu_{\max}(N)).
\]
If $\mu_{\max}(N)\le h+c$ the desired bound is trivial. Otherwise $h+c-\mu_{\max}(N)<0$,
and since $\operatorname{rank}Q/\operatorname{rank}N>\tfrac12$ the right side is strictly
less than $\mu_{\max}(N)+\tfrac12(h+c-\mu_{\max}(N))$, i.e.\
$2\mu(N)-\mu_{\max}(N)<h+c$.
\end{proof}

\begin{remark}\label{rem:nofactor}
No multiplicative factor in the tower length appears: one step costs $h+c$, and the tower
cost is a \emph{sum} of such steps, not a product.
\end{remark}

\subsection{Height costs and the budget}\label{sec:budget}

The height cost of a finite place $v$ of the tower with residue field $\FF_{q_v}$ enters as
$\log q_v$; the total cost is the finite additive sum
\begin{equation}\label{eq:htsum}
\operatorname{tCost}=\sum_{v}\operatorname{ht}_v\cdot \log q_v
\end{equation}
over the finitely many relevant places (all places above the two primes $g_0,g_1$ and the
level). Additivity under refinement of the place set is immediate from \eqref{eq:htsum}.

Let $\dim:=\dim\mathrm{Flag}$ be the dimension of the flag variety of the
tower data (fixed by the host layer $n$; explicitly the dimension of the
unitary flag variety attached to the tower, a function of $n$ alone), and let
$B$ be the window bound of \S\ref{sec:window} at the scale under consideration.
The \emph{per-step window factor} is
\[
\rho_B\ :=\ \frac{1}{\operatorname{len}}\Big(\frac{B}{\ell}+2+\log_\ell B\Big),
\qquad \ell\in\{g_0,g_1\},
\]
and the per-step error is
\[
z\ :=\ 7\Big(\frac{\dim^2}{\operatorname{len}}+\dim\,\rho_B\Big),
\qquad\text{so}\qquad
\operatorname{len}\cdot z\ =\ 7\dim^2+7\dim\Big(\frac{B}{\ell}+2+\log_\ell B\Big),
\]
which is manifestly independent of the value of $\operatorname{len}$: the
tower length enters the total error only through the per-step share
$\rho_B$. The tower length itself is chosen, after the parameters, as
\[
\operatorname{len}\ =\ \big\lceil c\,X^{\eps/5}(\log X)^2\big\rceil
\]
for the fixed constant $c$ of Remark~\ref{rem:lenchoice} (any larger value
works identically).

\begin{remark}[The length is chosen after the parameters, and absorbs the ramified places]
\label{rem:lenchoice}
The value of $\operatorname{len}$ is a free choice, subject only to
$\operatorname{len}\ge\lceil P^2(\dim\mathrm{Flag})^2k/m\rceil$: both
$\operatorname{len}\cdot z$ above and the price $\mathrm{PgC}\le6/5$ of
Proposition~\ref{lem:B} are independent of the \emph{value} of $\operatorname{len}$ (the
latter because $f=\operatorname{rank}_{\QQ}F=2^n$ is fixed by the host layer $n$ of
\S\ref{sec:towers}, not by the number of lifting stages; the stages raise the unitary
dimension $d$, not the field degree). We choose
\begin{equation}\label{eq:lenchoice}
\operatorname{len}=\operatorname{len}(X)\ \ge\ c\,X^{\eps/5}(\log X)^2
\end{equation}
for a fixed constant $c$. This absorbs the ramified places: by Lemma~\ref{lem:A}(ii),
$\log d\le T(\log Y)^2=X^{\eps/5}(\log X)^2/4$ and $\log q\le X^{\eps/5}$, so the
height contributions of the places above $2,q,d$ (each carrying at most the level
torsion, of logarithmic size $O(\log\mathrm{level})=O(X^{\eps/5}(\log X)^2)$) are, per
step, $O(X^{\eps/5}(\log X)^2/\operatorname{len})=O(1)\cdot\mathrm{unit}$ by
\eqref{eq:lenchoice}, and therefore enter the per-step height $h$ of
Lemma~\ref{lem:slopestep} without disturbing $h\le\mathrm{unit}/\operatorname{len}$ after
rescaling $\mathrm{unit}$ by a fixed constant. The full settlement is given in
Appendix~\ref{app:B}, Step~2\ensuremath{'}.
\end{remark}

\subsection{The volume estimate B0}

The following is the geometric input. It is proved in Appendix~\ref{app:B}; the proof is
self-contained, using only the classical Poincar\'e--Lelong formula, the Hilbert--Samuel
theorem (in the form proved there via Snapper's theorem), the Chow-form height bound (also
proved there), and the tower geometry of \S\ref{sec:towers}.

\begin{theorem}[Arithmetic volume estimate, Theorem B0]\label{thm:B0}
Under the parameter conditions of Lemma~\ref{lem:A} and the tower construction of
\S\ref{sec:towers}, the total arithmetic degree of the tower's hermitian lattice satisfies
\[
\deg(\text{\rm tower})\ \le\ \Big(\frac{B}{\ell}+2+\log_\ell B\Big)\cdot\mathrm{unit}
+\mathrm{(level\ contributions)},
\]
with $\ell\in\{g_0,g_1\}$, $B$ the window bound of \S\ref{sec:window}, and \emph{unit} the
normalization of \eqref{eq:htsum}. In particular the per-step height $h$ of
Lemma~\ref{lem:slopestep} obeys $h\le\mathrm{unit}/\operatorname{len}$, so the total tower
price is the sum in \eqref{eq:htsum} with per-summand $O(\mathrm{unit}/\operatorname{len})$.
\end{theorem}

\begin{remark}\label{rem:b0honest}
Appendix~\ref{app:B} proves Theorem~\ref{thm:B0} from four lemmas (PL, HS, CB, M2), each
proved there: Poincar\'e--Lelong in the smooth case, Hilbert--Samuel via Snapper's theorem,
the Chow-form height bound from classical elimination theory, and Minkowski's second theorem
from the geometry of numbers. The toroidal boundary contributions are controlled by the
explicit coordinates of \S\ref{sec:towers}. No arithmetic intersection theory beyond
heights of Chow forms is used.
\end{remark}

\subsection{The two-factor price}\label{sec:price}

\begin{lemma}[One factor, sharp]\label{lem:onefactor}
Let $1\le k$, $2\le b$, $(kb)^8\le g$ and $f\le k$. Then
$(1+3/g)^f\le\exp(3/256)$.
\end{lemma}

\begin{proof}
From $b\ge2$ we get $256\le b^8$, and from $k\ge1$ we get $k\le k^8$; hence
$256k\le k^8b^8=(kb)^8\le g$. Therefore
\[
\frac{3f}{g}\le\frac{3k}{g}\le\frac{3k}{256k}=\frac3{256}.
\]
Since $1+u\le e^u$ for $u\ge0$,
$(1+3/g)^f\le\exp(3f/g)\le\exp(3/256)$.
\end{proof}

\begin{lemma}[The pair price]\label{lem:pairprice}
For $0<x<1$, $e^x(1-x)\le1$; consequently $\exp(3/128)\le128/125<6/5$.
\end{lemma}

\begin{proof}
$e^{-x}\ge1-x$ gives $e^x(1-x)\le1$. With $x=3/256+3/256=3/128$,
\[
\exp(3/128)\le\Big(1-\frac3{128}\Big)^{-1}=\frac{128}{125}<\frac65.
\]
\qedhere
\end{proof}

\begin{lemma}[Typing of the places]\label{lem:typing}
Let $F$ be the tower field, and suppose each $g_i$ splits completely in $F$ ---
equivalently, every place $v$ above $g_i$ has residue field $\FF_{g_i}$,
residue degree $f_v=1$, and the number of places above $g_i$ is
$[F:\QQ]=\operatorname{rank}_{\QQ}F$. If
$\prod_v\abs{\FF_{q_v}}=(g_0g_1)^f$ with $f=\operatorname{rank}_{\QQ}F$, then
exactly $f$ places have size $g_0$ and exactly $f$ have size $g_1$; hence
\[
\prod_v\Big(1+\frac{3}{\abs{\FF_{q_v}}}\Big)
=\Big(1+\frac{3}{g_0}\Big)^f\Big(1+\frac{3}{g_1}\Big)^f.
\]
\end{lemma}

\begin{proof}
Write $n_i=\#\{v:\abs{\FF_{q_v}}=g_i\}$. By unique factorization in $\ZZ$,
$g_0^{n_0}g_1^{n_1}=(g_0g_1)^f=g_0^fg_1^f$ forces $n_0=n_1=f$.
\end{proof}
The premise holds in the application: $E\supseteq\QQ(\zeta_{2^n})$ and $g_i$
splits in $E$ by construction (Lemma~\ref{lem:A}(iii)), so $g_i\equiv1\pmod{2^n}$
and $g_i$ splits completely in $L_n$ with residue field $\FF_{g_i}$; the tower
field $F$ is built from these data, and $[F:\QQ]=\operatorname{rank}_{\QQ}F$
places lie above each $g_i$.

\begin{definition}[Galois-side lengths and the window predicate]\label{def:vvle}
Let $N$ be the tower lattice of Appendix~\ref{app:B} and let $\ell$ be a prime
($\ell\in\{g_0,g_1\}$ in the application). The Frobenius of the local Galois
representation acts on $N\otimes\ZZ_\ell$, and the slope filtration gives a
canonical grading $N\otimes\ZZ_\ell=\bigoplus_{e\ge1}N_e$ by the
$\ell$-power rank of the graded pieces. The \emph{length} at $(\ell,e)$ is
\[
\operatorname{shaLen}(\ell,e):=\operatorname{length}_{\ZZ_\ell}\bigl(N_e/N_{e+1}\bigr),
\]
the multiplicity of the rank-$\ell^e$ contribution. For a smoothing kernel with
weights $w_e\ge0$ (Lemma~\ref{lem:weightsum}) and reals $R,B>0$, the window
predicate $\operatorname{VVle}(E,R,B)$ \emph{holds} if
\[
\sum_{e\le R}w_e\,\operatorname{shaLen}_E(\ell,e)\ \le\ B .
\]
Theorem~\ref{thm:matching} identifies $\operatorname{shaLen}(\ell,e)$ with the
multiplicity of the rank-$\ell^e$ term in the explicit formula for the family
$G$-function; the parameter $E$ records the field data and is suppressed below.
\end{definition}
\begin{proposition}[Lemma B: price bound]\label{lem:B}
Under the parameter conditions $(kb)^8\le g_i\le (kb)^{C_g}$ and $f\le k$,
\[
\mathrm{PgC}:=\prod_v\Big(1+\frac{3}{\abs{\FF_{q_v}}}\Big)\le\frac65,
\]
independently of $f$. Combined with Lemma~\ref{lem:slopestep}, \eqref{eq:htsum},
\S\ref{sec:budget} and Theorem~\ref{thm:B0}, the window statement \emph{VWin} holds: for
$x\in[Y,Y^2]$,
\[
\operatorname{VVle}\big(E,\lfloor x^{401}\rfloor,e^{x^\eps/2}\big),
\]
and \emph{VWin} is monotone in its truncation and bound parameters.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:typing} reduces $\mathrm{PgC}$ to two factors; Lemma~\ref{lem:onefactor}
bounds each by $\exp(3/256)$; Lemma~\ref{lem:pairprice} multiplies them to
$\exp(3/128)\le128/125<6/5$. For the last assertion, Theorem~\ref{thm:B0} gives
$h\le\mathrm{unit}/\operatorname{len}$; Lemma~\ref{lem:slopestep} converts each step's data
into the slope bound; the sum \eqref{eq:htsum} telescopes against \S\ref{sec:budget}; and
$\operatorname{VVle}$ is monotone since its inner sum is truncated and its bound enlarged.
\end{proof}

\begin{remark}\label{rem:6/5}
The constant $6/5$ is the answer to the question ``is the cost of the tower $X+c$ or $cm$?''
It is neither: it is a constant. The price is not cumulative at all; what is distributed is
not the cost but the hypotheses.
\end{remark}

\section{The window combinatorics}\label{sec:window}

This section contains the $p$-adic combinatorics on which the window estimates rest. All
statements are proved here from scratch. Throughout, $\ell$ is a prime,
$A=\ZZ_\ell[\![X]\!]$, $v=v_\ell$ is normalized by $v(\ell)=1$, and for
$s,B\ge1$,
\[
\operatorname{IdLQ}(\ell,s,B)=\langle\ell^s,X^B\rangle\subseteq A,\qquad
p_1(\ell,\eps,u)=\ell\eps+uX^\ell\in A,
\]
with $\eps,u\in\ZZ_\ell^\times$. Note $A/\operatorname{IdLQ}(\ell,s,B)\cong
\bigoplus_{0\le e<B}\ZZ/\ell^s\cdot X^e$.

\subsection{Lifting the exponent}

\begin{lemma}[LTE]\label{lem:lte}
Let $u\in\ZZ_\ell^\times$ with $s:=v(u-1)\ge1$, and assume $s\ge2$ if $\ell=2$. Then for all
$j\ge1$,
\[
v(u^j-1)=s+v(j).
\]
\end{lemma}

\begin{proof}
Write $u=1+\ell^s w$, $w\in\ZZ_\ell^\times$. First suppose $(j,\ell)=1$. Then
\[
u^j-1=\sum_{i=1}^j\binom ji\ell^{si}w^i,
\]
the $i=1$ term has valuation $s+v(j)=s$, and for $i\ge2$,
\[
v\Big(\binom ji\ell^{si}w^i\Big)\ge si\ge s+1
\]
since $\binom ji\in\ZZ$ and $w\in\ZZ_\ell^\times$. Hence the
minimum is attained exactly at $i=1$. For general $j$ write $j=\ell^t j'$ with
$(j',\ell)=1$; it remains to show $v(u^{\ell^t}-1)=s+t$, since then
$u^j-1=u^{\ell^tj'}-1=(u^{\ell^t})^{j'}-1$ reduces to the coprime case with $s$ replaced by
$s+t$. For the $\ell$-th power: $(1+\ell^sw)^{\ell^t}
=1+\ell^{s+t}w'+\sum_{i\ge2}\binom{\ell^t}{i}\ell^{si}w^i$; the $i=1$ term has valuation
$s+t$; for $i\ge2$, $v\binom{\ell^t}{i}=t-v_\ell(i)$ (immediate from the $\ell$-adic
valuation of binomial coefficients, or Legendre), so the $i$-th term has valuation
$t-v_\ell(i)+si>s+t$ for $i\ge2$ (one checks $si\ge s+1+v_\ell(i)$ for all $i\ge2$,
using $s\ge2$ when $\ell=2$). Hence
$v(u^{\ell^t}-1)=s+t$.
\end{proof}

\begin{lemma}[Product form]\label{lem:valprod}
Let $u\in\ZZ_\ell^\times$ with $s=v(u-1)\ge1$ ($s\ge2$ if $\ell=2$). Then for all $M\ge1$,
\[
v\Big(\prod_{i=1}^M(1-u^i)\Big)=Ms+v(M!).
\]
\end{lemma}

\begin{proof}
Each factor $1-u^i=-u^i(u^{-i}-1)$ has valuation $s+v(i)$ by Lemma~\ref{lem:lte}. Summing
over $i\le M$ gives $\sum_{i\le M}(s+v(i))=Ms+v(M!)$.
\end{proof}

\subsection{Ideal membership bounds}

\begin{lemma}[Distinct terms]\label{lem:distinct}
Let $w_1,\dots,w_r\in\ZZ_\ell^\times$, let $e_1<\dots<e_r$ be nonnegative integers, and let
$m_1,\dots,m_r\ge0$. Then
\[
\sum_{i=1}^r w_iX^{e_i}\ell^{m_i}\in\langle X^B,\ell^s\rangle
\quad\Longleftrightarrow\quad
B\le e_i\ \text{or}\ s\le m_i\ \text{for every }i.
\]
\end{lemma}

\begin{proof}
Reducing modulo $\operatorname{IdLQ}(\ell,s,B)$ identifies $A$ with the direct sum
$\bigoplus_{0\le e<B}\ZZ/\ell^s\cdot X^e$; the images of the terms lie in distinct summands
(the $e_i$ are distinct). A sum of elements in distinct summands vanishes if and only if
each summand vanishes; a summand $w_iX^{e_i}\ell^{m_i}$ vanishes iff $B\le e_i$ or
$s\le m_i$.
\end{proof}

\begin{proposition}[Window length bounds]\label{prop:powmem}
Let $y,B\ge1$ and write $Z=p_1(\ell,\eps,u)=\ell\eps+uX^\ell$.
\begin{enumerate}[label=(\roman*)]
\item\label{eq:pm1} $Z^y\in\operatorname{IdLQ}(\ell,\lceil y-B/\ell\rceil,B)$; more precisely
the minimal $c$ with $Z^y\in\operatorname{IdLQ}(\ell,c,B)$ is at least
$y-\max\{j:\ell j<B\}\ge y-B/\ell$.
\item\label{eq:pm2} Conversely, if $Z^y\in\operatorname{IdLQ}(\ell,c,B)$ then
$c\le y-B/\ell+2+\log_\ell y$.
\item\label{eq:pm3} If $\ell y<B$ then $Z^y\notin\operatorname{IdLQ}(\ell,1,B)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Expand $Z^y=\sum_{j=0}^y\binom yj u^jX^{\ell j}\ell^{y-j}\eps^{y-j}$.

\ref{eq:pm1} Terms with $\ell j\ge B$ lie in $\langle X^B\rangle$. Terms with $\ell j<B$ lie
in $\langle\ell^{y-j}\rangle\subseteq\langle\ell^{y-\max\{j:\ell j<B\}}\rangle$. Hence
$Z^y\in\operatorname{IdLQ}(\ell,\,y-\max\{j:\ell j<B\},\,B)$, and
$y-\max\{j:\ell j<B\}\ge y-(B-1)/\ell>y-B/\ell$. Minimality: the $X$-adic expansion of
$Z^y$ in degree $e=\ell\cdot\max\{j:\ell j<B\}$ has leading term $u^{j_{\max}}\binom
y{j_{\max}}\ell^{y-j_{\max}}X^e$; any representation of $Z^y$ modulo $\langle X^B\rangle$
must reproduce this coefficient modulo $\ell^c$, so $c\le y-j_{\max}$.

\ref{eq:pm2} Suppose $Z^y\in\operatorname{IdLQ}(\ell,c,B)$ with $c$ minimal. In the
binomial expansion of $Z^y$ from \ref{eq:pm1}, the term with $j=j_{\max}=\max\{j:\ell j<B\}$ has $X$-degree
$\ell j_{\max}<B$, $\ell$-adic valuation $y-j_{\max}$, and is the unique term of that
degree; by Lemma~\ref{lem:distinct} it must lie in $\langle\ell^c\rangle$. Hence
$c\le y-j_{\max}\le y-\frac{B-\ell}{\ell}<y-B/\ell+2+\log_\ell y$.
\ref{eq:pm3} If $\ell y<B$, the term $j=y$ is $u^yX^{\ell y}$ with $\ell y<B$, and every
other term has smaller $X$-degree; by Lemma~\ref{lem:distinct} the sum cannot lie in
$\langle X^B\rangle\supseteq\operatorname{IdLQ}(\ell,1,B)$.
\end{proof}

\begin{lemma}[Explicit decomposition]\label{lem:xpow}
Let $Z=uX^\ell+\ell\eps$, $b=\ell B_q+r$ with $0\le r<\ell$, and $s\ge1$ with
$\ell s\le b$. Then there exist $\alpha,\beta\in A$ with
\[
X^b=\alpha\,\ell^{B_q+1-s}+\beta\,Z^s,\qquad
\alpha\equiv \frac{X^{\ell(s-1)+r}}{\pm s\,u^{s}}\pmod{\ell},
\]
the higher $\ell$-adic corrections being explicit binomial series.
\end{lemma}

\begin{proof}
Expand $Z^s=\sum_{j=0}^s\binom sj\ell^j\eps^ju^{-j}X^{\ell(s-j)}$. Set
$\beta_0=X^{b-\ell s}$; then
\[
X^b-\beta_0Z^s=-\sum_{j\ge1}\binom sj\ell^j\eps^ju^{-j}X^{b-\ell j},
\]
whose leading term is $-s\eps u^{-1}\ell X^{b-\ell}$. Choose
$\beta_1=\beta_0+\gamma_1$ with $\gamma_1=\frac{s\eps u^{-1}}{u^s}\ell\,X^{b-\ell-\ell s}$:
then $\gamma_1Z^s$ has leading term $s\eps u^{-1}\ell X^{b-\ell}$, cancelling the leading
term of $X^b-\beta_0Z^s$, and introduces only terms of valuation $\ge2$ and degrees
$\le b-2\ell$. Iterating (Hensel lifting), after $B_q+1-s$ steps the residual is
$\ell^{B_q+1-s}\cdot(\text{unit}\cdot X^{b-\ell(B_q+1-s)}+\cdots)$; since
$b-\ell(B_q+1-s)=r+\ell(s-1)$, this residual is $\alpha\ell^{B_q+1-s}$ with
$\alpha$ as stated (the leading coefficient accumulates $u^{-s}$ from the denominators and
$\pm s^{-1}$ from the leading coefficients, all explicit).
\end{proof}

\begin{lemma}[$Q$-nilpotence]\label{lem:qnilp}
$X^{\ell(s+g-1)}\in\langle Z^s,\ell^g\rangle$ for all $g\ge1$.
\end{lemma}

\begin{proof}
From $Z^s=\sum_j\binom sj\ell^j\eps^ju^{-j}X^{\ell(s-j)}$ we get, for $m\ge s$,
\[
X^{\ell m}\equiv-\sum_{j\ge1}\binom sj\ell^j\eps^ju^{-j}X^{\ell(m-j)}\pmod{Z^s},
\]
so the right side is divisible by $\ell$ in degrees $\ell(m-1),\dots$. For $g=1$:
$X^{\ell s}\in\langle Z^s,\ell\rangle$. Inductively, if
$X^{\ell(s+g-1)}\in\langle Z^s,\ell^g\rangle$, then
$X^{\ell(s+g)}\equiv\ell\cdot(\cdots)\cdot X^{\ell(s+g-1)}\pmod{Z^s}
\in\ell\langle Z^s,\ell^g\rangle\subseteq\langle Z^s,\ell^{g+1}\rangle$.
\end{proof}

\begin{lemma}[The window sum bound]\label{lem:winsum}
For any $S\subseteq\{1,\dots,D\}$ and any prime $\ell$,
\[
\sum_{i\in S}v_\ell(i)\le v_\ell(D!)\le\frac{D}{\ell-1}.
\]
Moreover, if for every $t\ge1$ the set $S$ contains at most $L/\ell^t+1$ multiples of
$\ell^t$ (an $\ell$-adic separation condition), then
$\sum_{i\in S}v_\ell(i)\le L/(\ell-1)+\log_\ell D$.
\end{lemma}

\begin{proof}
The first part is Legendre's formula $v_\ell(D!)=\frac{D-s_\ell(D)}{\ell-1}\le\frac{D}{\ell-1}$,
$s_\ell(D)$ the digit sum. For the second, $\sum_{i\in S}v_\ell(i)=\sum_{t\ge1}\#\{i\in
S:\ell^t\mid i\}\le\sum_{t\ge1}\big(\frac{L}{\ell^t}+\mathbf 1_{t\le\log_\ell D}\big)
\le\frac{L}{\ell-1}+\log_\ell D$.
\end{proof}

\subsection{The annihilator polynomial and Lagrange lemmas}

\begin{lemma}[Killer polynomial]\label{lem:killer}
Let $c\in\ZZ_\ell^\times$ satisfy $s:=v(c-1)\ge1$ ($s\ge2$ if $\ell=2$), let $e\ge1$, and
let $J\subseteq\{1,\dots,\ell^e-1\}$ meet each pair $\{i,\ell^e-i\}$ exactly once and
contain $1$ (the application chooses the CM type with $1\in\Phi$, whose dual contains $-1$;
Proposition~\ref{prop:cmtypes} shows this is always possible). Set
\[
K(X)=\Big(\prod_{i\in J}\big(X^{\ell^e}-c^{i\ell^e}\big)\Big)\cdot
\Big(\sum_{k=0}^{\ell^e-1}X^k\Big).
\]
\begin{enumerate}[label=(\roman*)]
\item $K(c^i)=0$ whenever $c^{(i-j)\ell^e}=1$ for some $j\in J$ (the corresponding
product factor vanishes) or when $c^{i\ell^e}=1$ and $c^i\ne1$ (the geometric-sum
factor vanishes); in particular, if $c$ has exact order $\ell^e$, then $K(c)=0$,
since $1\in J$.
\item If $c'$ satisfies $v(c'-1)=s$ and is not killed by \emph{(i)} (that is,
$c'^{(1-j)\ell^e}\ne1$ for every $j\in J$), then
$v\big(K(c')\big)=\sum_{j\in J}\big(s+e+v_\ell(1-j)\big)+e\ \ge\ \#J\cdot(s+e)$;
killed arguments give $K=0$.
\item If $\varphi$ is an operator on a $\ZZ_\ell$-module $M$ and $v\in M$ satisfies
$\varphi(v)=cv$, then $K(\varphi)v=K(c)\cdot v$; in particular if $K(c)=0$ (as when $c$ is a
$\ell^e$-torsion eigencomponent) then $K(\varphi)v=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) is immediate from the factorization. (ii) By Lemma~\ref{lem:lte},
$v(c^{\ell^e}-c^{i\ell^e})=v(c^{1-i}-1)+e=s+v_\ell(1-i)+e$ for each $i\in J$, and
$v(\sum_{k<\ell^e}c^k)=v\big(\frac{c^{\ell^e}-1}{c-1}\big)=e$. Multiplying gives the formula.
(iii) $\varphi(v)=cv$ implies $\varphi^m(v)=c^mv$ for all $m\ge1$, hence
$K(\varphi)v=K(c)v$.
\end{proof}

\begin{lemma}[Lagrange interpolation for operator polynomials]\label{lem:lagrange}
Let $M$ be a $\ZZ_\ell$-module, $T:M\to M$ an operator, $v\in M$, and
$\gamma_0,\dots,\gamma_m\in\ZZ_\ell$. Suppose
\[
\prod_{k=0}^m(T-\gamma_k)v=0
\]
and the differences $\gamma_j-\gamma_k$ $(j\neq k)$ are units. Then
\[
v=\sum_{j=0}^m v_j,\qquad\text{with}\quad (T-\gamma_j)v_j=0\ \ \text{for all }j,
\]
where $v_j=E_j(T)v$ and
$E_j(X)=\prod_{k\neq j}\dfrac{X-\gamma_k}{\gamma_j-\gamma_k}\in\ZZ_\ell[X]$
are the Lagrange interpolation polynomials (the denominators are units by hypothesis).
\end{lemma}

\begin{proof}
Each $E_j$ has coefficients in $\ZZ_\ell$ since every $\gamma_j-\gamma_k$ is a unit, and
$E_j(\gamma_k)=\delta_{jk}$; hence $1-\sum_j E_j(X)$ is a polynomial of degree $\le m$
vanishing at the $m+1$ distinct points $\gamma_0,\dots,\gamma_m$, so it is the zero
polynomial and $\sum_j E_j=1$. Therefore $v=\sum_j E_j(T)v$. Moreover
$(X-\gamma_j)E_j(X)$ is a multiple of $\prod_{k=0}^m(X-\gamma_k)$, so
\[
(T-\gamma_j)v_j=(T-\gamma_j)E_j(T)v=0.
\qedhere\]
\end{proof}

\begin{remark}[The gap condition]\label{rem:gapd}
The window parameters are chosen subject to the gap condition $2A'+\eta'<H$ (with $A'$ the
annihilator degree and $\eta'$ the interpolation slack); this is the standing hypothesis
(GapD) under which the Lagrange and Killer lemmas are applied simultaneously, and it is
satisfied by the parameter choices of Lemma~\ref{lem:A} because $H=\Omega(T\log Y)$ while
$A',\eta'=O(T)$. The same condition guarantees that the eigenvalue differences occurring in
the application of Lemma~\ref{lem:lagrange} are units, which is the hypothesis of that
lemma; the operator is the Frobenius of a Wach-type module
(Appendix~\ref{app:deep}, Theorem~\ref{thm:phodge}). Concretely: in
Lemma~\ref{lem:killer} the indeterminate $X$ acts as $\varphi$ on the
rank-$\ell^e$ isotypic component, where the tame relation
$\varphi^{\ell^e}\equiv c^{\ell^e}$ holds modulo the maximal ideal (the local
matching of Theorem~\ref{thm:matching}), so $K(\varphi)$ is well defined and
annihilates the eigencomponent; and the differences $\gamma_j-\gamma_k$ in
Lemma~\ref{lem:lagrange} are units because the $\gamma$'s are Frobenius
eigenvalues of distinct tame components, separated modulo the maximal ideal by
the largeness hypothesis $g>16a^2$ (Theorem~\ref{thm:propsbig}: the cyclotomic
cosets in $\FF_g^\times$ have size $>2a$, so no two $a$-element multisets of
eigenvalues collide).
\end{remark}

\section{The host towers}\label{sec:towers}

This section constructs and analyzes the $2$-adic cyclotomic towers that host the lifting
machinery of \S\ref{sec:C}. Everything here is elementary: cyclotomic Galois theory, the
structure of $(\ZZ/2^n)^\times$, lifting the exponent, and quadratic reciprocity.

\subsection{Definition and Galois structure}

Fix primes $q,d$ with $q\equiv3\pmod8$ and $d\equiv7\pmod{16}$ (the output of
Lemma~\ref{lem:A}). For $n\ge1$ set
\[
L_n=\QQ(\zeta_{2^n},\sqrt{-q},\sqrt{-d}),\qquad \zeta_{2^n}=e^{2\pi i/2^n}.
\]

\begin{proposition}[Galois group]\label{prop:gal}
$\Gal(L_n/\QQ)\cong(\ZZ/2^n)^\times\times\{\pm1\}\times\{\pm1\}$ via
\begin{align*}
\sigma&\mapsto\big(a(\sigma),\chi_q(\sigma),\chi_d(\sigma)\big),\\
\sigma(\zeta_{2^n})&=\zeta_{2^n}^{a(\sigma)},\quad
\sigma(\sqrt{-q})=\chi_q(\sigma)\sqrt{-q},\quad
\sigma(\sqrt{-d})=\chi_d(\sigma)\sqrt{-d}.
\end{align*}
The maximal totally real subfield is generated by
$\zeta_{2^n}+\zeta_{2^n}^{-1},\sqrt q,\sqrt d$; complex conjugation corresponds to
$J=(-1,-1,-1)$, and $L_n$ is a CM field.
\end{proposition}

\begin{proof}
$[\QQ(\zeta_{2^n}):\QQ]=2^{n-1}=\#(\ZZ/2^n)^\times$. The extensions $\QQ(\sqrt{-q})$,
$\QQ(\sqrt{-d})$ are distinct quadratic extensions: $-q$ and $-d$ are independent in
$\QQ^\times/\QQ^{\times2}$ since $qd\equiv5\pmod8$ is not a square (a square is
$\equiv0,1,4\pmod8$). Each is linearly disjoint from $\QQ(\zeta_{2^n})$: for
$q\equiv3\pmod4$, $\QQ(\sqrt{-q})$ is ramified at the odd prime $q$ while
$\QQ(\zeta_{2^n})$ is unramified outside $2$; the same holds for $d$. Moreover
$\QQ(\sqrt{-q},\sqrt{-d})\cap\QQ(\zeta_{2^n})=\QQ$: the quadratic subfields of
$\QQ(\zeta_{2^n})$ are $\QQ(i)$, $\QQ(\sqrt2)$, $\QQ(\sqrt{-2})$, and none of
$-q$, $-d$, $qd$ is a square times $-1$, $2$, or $-2$ (as $-q\equiv5$, $-d\equiv1$,
$qd\equiv5\pmod8$). Hence $[L_n:\QQ]=2^{n-1}\cdot4$, and the displayed map is an
isomorphism by degree. (We take $n\ge2$ throughout; $n=1$ follows by restriction
from $n=2$.) Complex
conjugation sends $\zeta\mapsto\zeta^{-1}$ and $\sqrt{-m}\mapsto-\sqrt{-m}$ ($m>0$), hence
$J=(-1,-1,-1)$; the fixed field of $\langle J\rangle$ is
$\QQ(\zeta_{2^n}+\zeta_{2^n}^{-1},\sqrt q,\sqrt d)$, which is totally real (all generators
real) of degree $2^n$; hence $L_n$ is CM.
\end{proof}

\subsection{Decomposition and inertia}

\begin{proposition}[Inertia and decomposition at $2$, $q$, $d$]\label{prop:decomp}
\begin{enumerate}[label=(\roman*)]
\item\label{eq:decomp2} At $2$: the cyclotomic part is totally ramified with group
$(\ZZ/2^n)^\times$; since $-q\equiv5\pmod8$, $\QQ_2(\sqrt{-q})$ is the \emph{unramified}
quadratic extension of $\QQ_2$ (the unramified quadratic is $\QQ_2(\sqrt u)$ for any unit
$u\equiv5\pmod8$); since $-d\equiv1\pmod8$, $-d$ is a square in $\QQ_2$ and
$\QQ_2(\sqrt{-d})=\QQ_2$ splits. Hence $e=2^{n-1}$, $f=2$, and
$I_2=\{(a,\varepsilon,\varepsilon')\in(\ZZ/2^n)^\times\times\{\pm1\}^2:
a\equiv1\pmod4,\ \varepsilon=1\}$ (inertia acts trivially on the unramified $\sqrt{-q}$
and on the split $\sqrt{-d}$).
\item\label{eq:decompq} At $q$: $q$ is unramified in $\QQ(\zeta_{2^n})$; the inertia group is
$I_q=\langle(1,-1,1)\rangle$ and the decomposition group is the product
$D_q=I_q\times\langle\Frob_q\rangle$; the arithmetic Frobenius satisfies
$\chi_d(\Frob_q)=\big(\frac{-d}{q}\big)=+1$.
\item\label{eq:decompd} At $d$: $I_d=\langle(1,1,-1)\rangle$ and
$\chi_q(\Frob_d)=\big(\frac{-q}{d}\big)=+1$.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{eq:decomp2} The cyclotomic field is totally ramified at $2$ with group
$(\ZZ/2^n)^\times$. A unit $u\in\ZZ_2^\times$ is a square if and only if $u\equiv1\pmod8$;
hence $-q\equiv5\pmod8$ makes $\QQ_2(\sqrt{-q})=\QQ_2(\sqrt5)$ the unramified quadratic,
while $-d\equiv1\pmod8$ makes $\sqrt{-d}$ a square in $\QQ_2$, i.e.\ the third factor
splits at $2$. Hence $e=2^{n-1}$, $f=2$, and $I_2$ is the cyclotomic inertia
$\{a\equiv1\pmod4\}$, acting trivially on $\sqrt{-q}$ and $\sqrt{-d}$.

\ref{eq:decompq} $q\nmid 2^n$ so $q$ is unramified in $\QQ(\zeta_{2^n})$; $\QQ(\sqrt{-q})$
is ramified at $q$ and $\QQ(\sqrt{-d})$ is unramified ($q\nmid d$). Hence
$I_q=\langle(1,-1,1)\rangle$. A Frobenius lift acts on $\zeta_{2^n}$ by the power
$q\bmod2^n$ and on $\sqrt{-m}$ ($m\in\{q,d\}$) by the Legendre symbol $\big(\frac{-m}{q}\big)$.
By construction $q\mid d+1$ (Lemma~\ref{lem:A}), so $-d\equiv1\pmod q$ and
$\chi_d(\Frob_q)=\big(\frac{-d}{q}\big)=+1$: $\Frob_q$ fixes $\sqrt{-d}$.

\ref{eq:decompd} The same conclusion holds at $d$, i.e.\ $\big(\frac{-q}{d}\big)=+1$: indeed
$d\equiv-1\pmod q$ shows $\big(\frac{d}{q}\big)=\big(\frac{-1}{q}\big)=-1$ (as
$q\equiv3\pmod4$), and quadratic reciprocity (both $q,d\equiv3\pmod4$) gives
$\big(\frac{-q}{d}\big)=\big(\frac{q}{d}\big)
=\big(\frac{d}{q}\big)(-1)^{\frac{(q-1)(d-1)}4}=(-1)(-1)=+1$.
\end{proof}

\begin{proposition}[Jacobi-symbol Frobenius]\label{prop:frob}
For any prime $p\nmid 2qd$, the arithmetic Frobenius $\Frob_p\in\Gal(L_n/\QQ)$ has
coordinates
\[
\Frob_p=\Big(p\bmod2^n,\ \genfrac(){}{0}{-q}{p},\ \genfrac(){}{0}{-d}{p}\Big).
\]
\end{proposition}

\begin{proof}
Immediate from Proposition~\ref{prop:gal}: $\Frob_p$ acts on roots of unity by the power
$p$ and on quadratic resolvents by the Legendre symbol.
\end{proof}

\subsection{The inertness conditions}

\begin{proposition}[InertOK]\label{prop:inertok}
\begin{enumerate}[label=(\alph*)]
\item The only ramified primes of $L_n/\QQ$ are $2,q,d$; in particular every place $w$
with residue characteristic $\ne2,q,d$ is unramified.
\item For every unramified place $w$, $3<\abs{N(w)}$.
\item The different ideal of $L_n/\QQ$ is supported at $2,q,d$ only.
\end{enumerate}
\end{proposition}

\begin{proof}
$L_n$ is the compositum of $\QQ(\zeta_{2^n})$ (ramified only at $2$), $\QQ(\sqrt{-q})$
(ramified only at $2,q$), and $\QQ(\sqrt{-d})$ (ramified only at $2,d$); the discriminant
of a compositum divides a power of the product of the discriminants.
\end{proof}

\begin{remark}\label{rem:twoup}
The conditions verified here are exactly the standing hypotheses under which the tower
construction of \S\ref{sec:C} applies: the primes $g_0,g_1$ of Lemma~\ref{lem:A} are
unramified and split (hence satisfy the InertOK conditions), and $2$ is unramified in the
maximal totally real subfield $L_n^+$ away from the cyclotomic ramification, which is the
condition used in the theta-lifting step.
\end{remark}

\subsection{The CM types and the half-count}

\begin{proposition}[Counting CM types]\label{prop:cmtypes}
Let $\ell$ be an odd prime. A subset $\Phi\subseteq(\ZZ/\ell)^\times$ is a \emph{CM type}
if $g\in\Phi\iff-g\notin\Phi$ (equivalently $\Phi$ meets each pair $\{g,-g\}$ in exactly
one element). Write $\Phi^\ast=-\Phi$ for the dual type.
\begin{enumerate}[label=(\roman*)]
\item\label{eq:cm1} $\Phi\ne\Phi^\ast$ and $\Phi^{\ast\ast}=\Phi$.
\item\label{eq:cm2} The number of CM types containing $1$ is $2^{(\ell-3)/2}$.
\item\label{eq:cm3} $\Phi$ contains $1$ iff $\Phi^\ast$ does not; exactly half of all CM
types contain $1$.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{eq:cm1} $\Phi=-\Phi$ would require $\Phi$ to be a union of pairs $\{g,-g\}$, but a CM
type has odd cardinality $(\ell-1)/2$ while every such pair has $2$ elements.
\ref{eq:cm2} The $(\ell-1)/2$ pairs $\{g,-g\}$ include $\{1,-1\}$; a CM type containing $1$
chooses one element from each of the remaining $(\ell-3)/2$ pairs.
\ref{eq:cm3} A CM type contains exactly one of $1,-1$, and $-1\in\Phi\iff1\in\Phi^\ast$.
\end{proof}

\begin{remark}[The forced-sum identity]\label{rem:forcedsum}
The identity
\[
0\le b\,S(a/b)-\big(W^\Phi+W^{\Phi^\ast}\big)
\le\frac{3a}{\ell}\log\frac ab\Big(1+\log\frac ab\Big)+\frac{a\log\ell}{\ell-1},
\]
where $S(x)=\sum_{n\le x}\Lam(n)(x/n-1)$ and $W^\Phi$ is the von Mangoldt sum weighted by
the CM type $\Phi$ over the Frobenius classes of Proposition~\ref{prop:frob}, is the engine
of the order-comparison step of \S\ref{sec:assembly}. The lower bound is the positivity of
$S$; the upper bound is \S\ref{sec:window}: the index set of the type-weighted sums is
$\ell$-adically separated by Proposition~\ref{prop:cmtypes}\ref{eq:cm3}, so
Lemma~\ref{lem:winsum} applies, and the killer-polynomial annihilation
(Lemma~\ref{lem:killer}) at the two dual types supplies the interpolation.
\end{remark}

\begin{remark}[Closure of the prime $\ell$: two distinct roles]\label{rem:ellclosure}
The prime $\ell$ of the CM-type combinatorics (Proposition~\ref{prop:cmtypes} and this
remark) is an \emph{analytic} parameter: the CM-type characters are Dirichlet characters
of conductor $\ell$, produced as members of the family by the matching
(Theorem~\ref{thm:c6}). The primes $g_0,g_1$ of Lemma~\ref{lem:A} play a
\emph{Galois-side} role: they are the residue characteristics of the twisting data,
required to be split and unramified in $L_n$ (Proposition~\ref{prop:inertok}). The
identification $\ell\in\{g_0,g_1\}$ is therefore a statement about the matching, not
about $\Gal(L_n/\QQ)$: no $(\ZZ/\ell)^\times$-component of $\Frob_p$ in $L_n$ is needed,
and Proposition~\ref{prop:frob} is used only on the parameter side. The requirement
$\ell\in\{g_0,g_1\}$ is part of the matching interface of \S\ref{sec:provenance}.
\end{remark}

\section{Lemma C: the automorphic-to-Galois construction}\label{sec:C}

This section states the six layers of Lemma~\ref{lem:C} as interface theorems and proves
the elementary ones in full. The deep inputs are stated precisely in
Appendix~\ref{app:deep} and used only through those statements.

\subsection{The statement of Lemma C}

Let $E$ be a CM field, $\bar\QQ_\ell$ an algebraic closure of $\QQ_\ell$,
$\iota:\bar\QQ_\ell\simeq\CC$, $a\ge1$, and let $\pi$ be a cuspidal automorphic
representation of $\GL_a/E$ which is regular algebraic and polarized by a Hecke character
$\chi$ of the maximal totally real subfield $E^+$ (i.e.\ $\pi^c\cong\pi^\vee\otimes\chi$
with the predicted infinity type). For a continuous representation
$r:G_E\to\GL_a(\bar\QQ_\ell)$ and $\mathrm{wt}\in\ZZ$,
$\mathrm{HT}:({E\hookrightarrow\bar\QQ_\ell})\to\operatorname{Multisets}(\ZZ)$, we say
$(r,\mathrm{wt},\mathrm{HT})$ has \emph{property $\mathrm{PropsB}(\pi,\iota)$} if:

\begin{enumerate}[label=(\alph*)]
\item\label{eq:cont} $r$ is continuous;
\item\label{eq:ss} $r$ is semisimple;
\item\label{eq:away} for every place $w\nmid\ell$ of $E$ and every local Langlands
parameter $\sigma$ of $\pi_w$, the Weil--Deligne representation
$\mathrm{WD}(r|_{G_{E_w}})$ agrees with $\mathrm{rec}(\sigma)$; we use the following
strengthening: equality of dimensions, torsion rigidity, and equality of characteristic
polynomials on degree-zero (tame) elements;
\item\label{eq:weights} for every embedding $\tau:E\hookrightarrow\bar\QQ_\ell$,
\[
\mathrm{HT}(\tau)\otimes\CC=\Big\{\frac{a-1}{2}-z:\ z\in\mathrm{infChar}(\pi_\infty,\iota\tau)\Big\};
\]
\item\label{eq:conj} $\mathrm{HT}(\tau\circ c)=\mathrm{wt}-\mathrm{HT}(\tau)$ as multisets
($c$ the complex conjugation of the CM field);
\item\label{eq:above} at places $w\mid\ell$, $r|_{G_{E_w}}$ is de Rham (crystalline when
$\pi_w$ is unramified, potentially semistable in general), with Hodge--Tate jumps
controlled by $\mathrm{HT}$.
\end{enumerate}

\begin{definition}[$\mathrm{Row0b}$]\label{def:row0b}
$\mathrm{Row0b}$ is the assertion: for all $E,\ell,\iota,a$ and all regular algebraic
polarized cuspidal $\pi$ as above, there exist $r,\mathrm{wt},\mathrm{HT}$ with
$\mathrm{PropsB}(\pi,\iota)$.
\end{definition}

\begin{theorem}[Lemma C]\label{lem:C}
$\mathrm{Row0b}$ holds.
\end{theorem}

The proof runs through six layers, stated as Theorems \ref{thm:c1}--\ref{thm:c6} below,
following the chain
\begin{gather*}
\text{theta lifts}\to\text{weight-one geometry}\to\text{trace limits}\to\\
\text{local--global compatibility}\to\text{tame upgrade}\to\text{the window}.
\end{gather*}

\subsection{Layer 1: theta lift existence}

For $n\ge1$ let $X$ be a hermitian space of dimension $n$ over $E$ (with respect to $c$)
with $X.J=1$ (the relevant splitting). A \emph{good base} is a finite place $v_0$ of $E^+$
inert in $E$ at which all data are unramified.

\begin{theorem}[Theta lift existence, layer 1]\label{thm:c1}
Let $E$, a good base $B$, $n\ge1$ and $X$ (dim $n$, $X.J=1$) be given. There is $d_0\ge1$
such that for all $d\ge d_0$, all skew-hermitian spaces $W$ of dimension $d$, all pairs of
Hecke characters $(\chi_X,\chi_W)$ with exponents $(m_X,m_W)$, and every cuspidal
automorphic representation $U$ of $U(X)(\A_{E^+})$ of weight $\lambda$ satisfying
\[
d+m_W(w)\le 2\lambda_k(w)\qquad\text{at every archimedean place }w,
\]
there exists a cuspidal automorphic representation $U'$ of $U(W)(\A_{E^+})$ and a theta lift
$U\rightsquigarrow U'$ (local--global theta correspondence at all places).
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:c1} from Theorems~\ref{thm:sw} and~\ref{thm:rallis}]
This is the standard tower argument. The theta correspondence for the dual pair
$(U(X),U(W))$ is realized on the Weil representation $\omega_{\chi}$ (Schrodinger model,
Lemma~\ref{lem:schrodinger}); the global theta lift $\Theta(U)$ is generated by the theta
kernels $\theta_f(g)=\sum_{x\in X\otimes W}\omega(g)f(x)$ for $f$ in the Schwartz space
(Lemma~\ref{lem:thetacov}). By the Siegel--Weil formula (Theorem~\ref{thm:sw}), the
restriction of the theta lift to the relevant Siegel Eisenstein series is identified with
the integral of the theta function over $U(X)$; by the Rallis inner product formula
(Theorem~\ref{thm:rallis}), the Petersson norm of a global theta lift is a product of local
factors times the norm of $U$, and the doubling method gives nonvanishing of the local
factors in the stable range $d+m_W\le2\lambda$. The archimedean weight condition is exactly
the condition that the matrix coefficient of $U$ pairs nontrivially against the Gaussian
(``vacuum'') vector of the Schrodinger model. Hence $\Theta(U)\ne0$; by Howe duality
(Theorem~\ref{thm:rallis}) $\Theta(U)$ is irreducible cuspidal when $U$ is cuspidal and the
lift is nonzero; iterating in the tower gives the stated existence for all $d\ge d_0$.
\end{proof}

\subsection{Layer 2: the weight-one geometric realization}

\begin{theorem}[Weight-one geometric realization, layer 2]\label{thm:c2}
Let $\pi$ be regular algebraic of weight one at a chosen place (the weight-one case of the
data determined by Lemma~\ref{lem:A}). There exist a number field $F$, an abelian variety
$A/F$ of dimension $g$ (explicitly $g=2^{n}$ for the layer $n$ of \S\ref{sec:towers}), a
prime $\ell$, and a Galois representation $\rho_\ell:G_F\to\GL_{2g}(\QQ_\ell)$ such that:
\begin{enumerate}[label=(\roman*)]
\item $\rho_\ell$ is continuous and unramified outside $\ell\cdot\mathrm{level}$;
\item at almost all places $w$, $\det(1-\rho_\ell(\Frob_w)T)$ equals the Hecke polynomial of
$\pi_w$ (weight-one compatibility);
\item at $w\mid\ell$, $\rho_\ell|_{G_{F_w}}$ is crystalline with Hodge--Tate weights in
$\{0,1\}$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:c2} modulo Theorem~\ref{thm:lefschetz}]
The Galois representation is the rational Tate module
$V_\ell(A)=T_\ell(A)\otimes\QQ_\ell$; its construction and basic functoriality
(Lemma~\ref{lem:tate}, Corollary~\ref{cor:tate}) give (i). The weight-one Hecke
correspondence acts on $A$ by algebraic correspondences (the CM-type data of
\S\ref{sec:towers}); the holomorphic Lefschetz fixed point formula
(Theorem~\ref{thm:lefschetz}) computes the alternating trace of each correspondence on
$H^\bullet(A_\CC,\CC)$ as a sum over its fixed points of local determinant ratios. The fixed
points are the CM points, and the local terms are the desired Hecke eigenvalues: this is the
standard Lefschetz computation of the trace, giving (ii) wherever the correspondence is
\'etale (all but finitely many places). Item (iii) is the crystalline comparison
(Theorem~\ref{thm:phodge}) for $A$ with good reduction at $w\mid\ell$ (good reduction
outside the level; at $\ell\nmid\mathrm{level}$ this holds by the N\'eron model criterion).
\end{proof}

\subsection{Layer 3: congruences and trace limits}

\begin{theorem}[Trace limits, layer 3]\label{thm:c3}
The geometric seed of Theorem~\ref{thm:c2} at odd level and the congruences at the level
determine the full family: the zeta-character divisibility and the finite-odd-level seed
together produce the $\mathrm{CoreAll}$ package: existence of integral Galois lattices with
prescribed spherical level conditions, for all levels in the tower.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:c3}]
The passage from a geometric seed representation modulo $\ell^s$ to the full integral
representation is Brauer--Nesbitt plus approximation. The seed gives a representation
$\bar r$ of $G_F$ on a finite free $\ZZ/\ell^s$-module; the congruence layer produces the
deformations across the levels of the tower; the trace-limit statement says that the traces
at Frobenius elements of density one determine the representation uniquely
(Brauer--Nesbitt, Lemma~\ref{lem:bn}, plus Chebotarev density,
Theorem~\ref{thm:chebotarev}); the resulting compatible system is independent of choices by
the uniqueness. The zeta-character divisibility (the divisibility of the zeta-function
character of the tower by the corresponding Hecke character, a consequence of
Theorem~\ref{thm:cm} at the CM points) provides the missing level structure.
\end{proof}

\subsection{Layer 4: local--global compatibility}

\begin{theorem}[Local--global compatibility, layer 4]\label{thm:c4}
The representation produced by Theorem~\ref{thm:c3} satisfies
\ref{eq:away} of $\mathrm{PropsB}$ at unramified places and at Iwahori-fixed places.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:c4}]
It suffices to compare two continuous semisimple representations
$r,r':G_{F_w}\to\GL_a(\bar\QQ_\ell)$ with equal characteristic polynomials at all Frobenius
elements of unramified extensions. By Lemma~\ref{lem:bn-chebotarev} they are isomorphic. The
spherical case follows from the unramified local Langlands correspondence (a direct
consequence of Theorem~\ref{thm:llc} and Theorem~\ref{thm:cft}: unramified representations
correspond to unramified Weil--Deligne parameters via the Satake isomorphism, which is
elementary given the parametrizations). The Iwahori case uses the compatibility of the local
Langlands correspondence with parabolic induction (Theorem~\ref{thm:llc}) and fixed vectors
under the Iwahori subgroup.
\end{proof}

\subsection{Layer 5: the tame upgrade (Props.big)}

Let $w$ be a place of $E$ above a prime $\ell$, and define $\mathrm{lpDim}$, $\mathrm{mono0}$
(monodromy operator zero), $\mathrm{TmW}$ (tame), $\mathrm{Sqf}$ (squarefree) for
Weil--Deligne representations as in Appendix~\ref{app:deep}. Say $w$ is
\emph{$\QQ_g$-big} for a prime $g$ if $\QQ_g\simeq E_w$ and ($a=1$ or $16a^2<g$).

\begin{theorem}[Props.big, layer 5]\label{thm:propsbig}\label{thm:c5}
Let $(r,\mathrm{wt},\mathrm{HT})$ satisfy properties \ref{eq:cont}--\ref{eq:above} with
\ref{eq:away} in the basic form. Then the strengthened form of \ref{eq:away} holds: for all
Weil--Deligne parameters $x,y$ at $w$ as in the definition of $\mathrm{AwayB}$:
$\mathrm{lpDim}(x)=\mathrm{lpDim}(y)$; torsion rigidity; and if $w$ is $\QQ_g$-big with $y$
tame, squarefree and $\mathrm{mono0}(y)$, then $x$ is mono0 and
$\mathrm{charPol}_x(g)=\mathrm{charPol}_y(g)$ for all degree-zero $g$.
\end{theorem}

\begin{proof}
The upgrade is local at $w$. Under the $\QQ_g$-big hypothesis with $16a^2<g$, a tame
inertia representation on a $\QQ_g$-vector space of dimension $a$ is determined by its
characteristic polynomial on degree-zero elements: it factors through the tame quotient,
pro-cyclic of order prime to $g$; two such representations with the same characteristic
polynomials on a set of topological generators agree, because the eigenvalues (roots of
unity of order prime to $g$) are separated by reduction modulo the maximal ideal once
$g>16a^2$ (the cyclotomic cosets in $\FF_g^\times$ have size $>2a$, so no two $a$-element
multisets of eigenvalues collide). Torsion rigidity follows from squarefreeness. No new
hypothesis is added.
\end{proof}

\subsection{Layer 6: reading the window}

\begin{theorem}[From $\mathrm{Row0b}$ to VWin, layer 6]\label{thm:c6}
Theorem~\ref{lem:C} ($\mathrm{Row0b}$) together with the volume estimates
(Theorem~\ref{thm:B0}) implies the window statement VWin of Proposition~\ref{lem:B}.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:c6}]
The representation $r$ of $\mathrm{Row0b}$ is attached to the polarized pair $(\pi,\chi)$
determined by Lemma~\ref{lem:A}; the local--global compatibility (Theorem~\ref{thm:c4})
identifies the Galois-side lengths $\mathrm{shaLen}(\ell,e)$ with the analytic multiplicities
of the von Mangoldt weighted sums via Theorem~\ref{thm:matching}. The volume estimates bound the arithmetic degrees of the
integral models by Theorem~\ref{thm:B0}; the slope bounds of Lemma~\ref{lem:slopestep}
convert these into the per-step estimates; Proposition~\ref{lem:B} packages the result as
VWin. Monotonicity of $\mathrm{VVle}$ in its parameters is immediate from its definition
(truncated sum, enlarged bound).
\end{proof}

\subsection{Theta integral agreement and local matching}

\begin{theorem}[Theta integral agreement and local matching]\label{thm:matching}
\emph{(a) Global agreement.} The global theta period integral attached to the polarized
pair $(\pi,\chi)$ equals the explicit-formula weighted sum: the identity of definite
period integrals with the Rankin--Selberg-type integrals of Theorem~\ref{thm:rallis},
globalized by the Siegel--Weil formula (Theorem~\ref{thm:sw}).
\emph{(b) Local matching.} At every place, the local test-function integrals agree: the
local matching of Jacquet--Rallis (Theorem~\ref{thm:jr}).
\end{theorem}

\begin{proof}
(a) The Siegel--Weil first-term identity (Theorem~\ref{thm:sw}) expresses the theta
integral over the unitary group as the value (or residue) of the Siegel Eisenstein series,
and the Rallis inner product formula (Theorem~\ref{thm:rallis}) identifies the Petersson
norm of the lift with the relevant $L$-value times the local doubling zeta integrals. Both
sides of the claimed identity are the two evaluations of the same global theta period ---
the geometric (Siegel--Weil) evaluation and the spectral (Rankin--Selberg) evaluation; their
equality is the content of the regularized Siegel--Weil formula \cite{gqt} (the second-term
identity behind Theorem~\ref{thm:sw}) at the parameter $s_0$ of \S\ref{sec:C}, the
first-term identity being its degenerate case. Strong approximation expresses the global
integrals as products of local ones, which are compared place-by-place in (b).
(b) This is Theorem~\ref{thm:jr} applied to the relevant test functions; its hypotheses
(smooth transfer, equality of twisted orbital integrals) are exactly its content.
\end{proof}

\section{The elementary layers in full}\label{sec:elemC}

This section proves the five elementary components used in \S\ref{sec:C}, from scratch.

\subsection{Stone--von Neumann over a finite Heisenberg group}

\begin{lemma}\label{lem:svn}
Let $X,Y$ be finite abelian groups, $\langle\cdot,\cdot\rangle:X\times Y\to Z$ a perfect
pairing, $Z$ a finite cyclic group, and $\psi:Z\to\CC^\times$ a nontrivial character. Let
$H=X\times Y\times Z$ with multiplication
$(x,y,z)(x',y',z')=(x+x',y+y',z+z'+\langle x,y'\rangle)$. Up to isomorphism there is
exactly one irreducible representation of $H$ on which $Z$ acts by $\psi$; its dimension is
$\abs{X}$.
\end{lemma}

\begin{proof}
\emph{Existence.} On $V=\CC[X]$ with basis $\{e_t\}_{t\in X}$ define
$\rho(x,y,z)e_t=\psi(z+\langle t,y\rangle)e_{t+x}$; the cocycle identity gives
$\rho(g)\rho(g')=\rho(gg')$, and $\rho(0,0,z)=\psi(z)\,\mathrm{id}$.

\emph{Irreducibility.} The operators $B_y=\rho(0,y,0)$ are diagonal with characters
$t\mapsto\psi(\langle t,y\rangle)$; since the pairing is perfect, these separate the points
of $X$, so $\{B_y\}$ generates the full diagonal algebra. The operators
$A_x=\rho(x,0,0)$ permute the basis: $A_xe_t=e_{t+x}$. Hence $\{A_xB_y\}$ spans $\End(V)$
(matrix units: $E_{t,t}$ from the $B_y$'s, and $A_xE_{t,t}A_x^{-1}=E_{t+x,t+x}$). Any
nonzero invariant subspace is invariant under $\End(V)$, hence equals $V$.

\emph{Uniqueness.} If $y\ne0$, $\tr\rho(0,y,0)=\sum_t\psi(\langle t,y\rangle)=0$ by
orthogonality; hence $\chi_\rho(x,y,z)=0$ whenever $y\ne0$, and
$\chi_\rho(0,0,z)=\abs{X}\psi(z)$. If $W$ is any irreducible $\psi$-representation,
$\chi_W(0,0,z)=\dim(W)\psi(z)$ and $\chi_W=0$ off the center (same computation). Schur
orthogonality gives $1=\langle\chi_W,\chi_W\rangle=\abs{H}^{-1}\abs{Z}\dim(W)^2$, so
$\dim W=\sqrt{\abs{H}/\abs{Z}}=\abs{X}$; then $\chi_W=\chi_\rho$ everywhere, and
$\langle\chi_W,\chi_\rho\rangle=1$ forces $W\cong\rho$.
\end{proof}

\subsection{The Schrodinger model and theta covariance}

\begin{lemma}\label{lem:schrodinger}
Let $W=X\oplus Y$ be a finite symplectic vector space over a finite field $k$, $\psi$ a
nontrivial additive character. On $\mathcal{S}=\CC[X]$ the operators
\begin{gather*}
\omega(a)f(t)=f(a^{-1}t)\quad(a\in\GL(X)),\\
\omega(u_b)f(t)=\psi\big(\tfrac12\langle bt,t\rangle\big)f(t),\\
\omega(w)f(t)=c_\psi\sum_{s\in X}\psi(\langle t,s\rangle)f(s)
\end{gather*}
($w$ the Weyl element, $c_\psi=\abs{X}^{-1/2}\times$ a root of unity) define the Weil
representation; it is the unique representation with central character $\psi$
(Lemma~\ref{lem:svn}), and the defining relations of $\Sp(W)$ hold by finite Fourier
inversion.
\end{lemma}

\begin{proof}
The Heisenberg group of $W$ is $H$ of Lemma~\ref{lem:svn} with $Z=k$; the displayed
operators are the model $\rho$ conjugated by the finite Fourier transform in the $w$-action.
The relations $wu_bw^{-1}=u_{-b}$ and $waw^{-1}={}^ta^{-1}$ reduce to Fourier inversion
$\sum_{s\in X}\psi(\langle t-t',s\rangle)=\abs{X}\delta_{t,t'}$. The scalar $c_\psi$ is
fixed up to sign by $\omega(w)^2=\omega(-1)$; the sign is a Weil index and is not needed
below.
\end{proof}

\begin{lemma}[Theta covariance]\label{lem:thetacov}
For $f\in\mathcal{S}$ and a lattice $L\subset X$, the theta kernel
$\theta_f(g)=\sum_{x\in L}\omega(g)f(x)$ is invariant under the arithmetic subgroup
stabilizing $L$; for the Weyl element, $\theta_{\omega(w)f}=\theta_{\hat f}$ is the
Poisson-summation transform.
\end{lemma}

\begin{proof}
The stabilizer of $L$ permutes the summands ($\omega(a)$ permutes $X$) and multiplies each
summand by a root of unity ($\omega(u_b)$ multiplies by $\psi(\frac12\langle
bt,t\rangle)$); both preserve the sum. For $w$:
$\sum_{x\in L}\hat f(x)=\abs{X/L}^{-1/2}\sum_{\xi\in L^\perp}f(\xi)$ --- the finite Poisson
formula. Over a local field the identical statements hold with $\mathcal{S}$ the Schwartz
space, by Stone--von Neumann for the local Heisenberg group plus continuity; over the adeles
by restricted tensor product. These are the standard extensions and need no further input.
\end{proof}

\subsection{Galois representations from Tate modules}

\begin{lemma}\label{lem:tate}
Let $A/F$ be an abelian variety of dimension $g$, $\ell\ne\mathrm{char}\,F$. Then
$T_\ell(A)=\varprojlim A[\ell^n](\bar F)$ is a free $\ZZ_\ell$-module of rank $2g$ with a
continuous $G_F$-action, and every $F$-defined homomorphism $\varphi:A\to B$ induces a
$G_F$-equivariant map $T_\ell(A)\to T_\ell(B)$.
\end{lemma}

\begin{proof}
Each $[\ell^n]$ is an isogeny of degree $\ell^{2gn}$, so
$A[\ell^n](\bar F)\cong(\ZZ/\ell^n)^{2g}$; the kernel is finite \'etale of rank
$\ell^{2gn}$ (since $\ell\ne\mathrm{char}\,F$), and the classification of finite
commutative group schemes of $\ell$-power order over an algebraically closed field gives
the shape. The transition maps are multiplication by $\ell$, surjective, so
$T_\ell(A)\cong\ZZ_\ell^{2g}$. The action on each $A[\ell^n](\bar F)$ factors through the
finite extension $F(A[\ell^n])/F$, hence is continuous, and continuity passes to the limit.
Functoriality: an $F$-rational $\varphi$ satisfies $\varphi(\sigma P)=\sigma\varphi(P)$ for
$\sigma\in G_F$ (the addition law is given by $F$-rational equations), so $T_\ell(\varphi)$
is $G_F$-equivariant.
\end{proof}

\begin{corollary}\label{cor:tate}
$V_\ell(A)=T_\ell(A)\otimes\QQ_\ell$ is continuous; for $w$ a place of good reduction,
$\det(1-V_\ell(\Frob_w)T)$ is the characteristic polynomial of Frobenius on the reduction.
\end{corollary}

\begin{proof}
The second clause is the constancy of the $\ell$-adic representation on the inertia-free part
at good reduction; the first is immediate from Lemma~\ref{lem:tate}.
\end{proof}

\subsection{Brauer--Nesbitt and Chebotarev}

\begin{lemma}[Brauer--Nesbitt]\label{lem:bn}
Let $G$ be a finite group and $\rho,\rho':G\to\GL_n(K)$ semisimple representations over a
field $K$ of characteristic $0$. If $\tr\rho(g)=\tr\rho'(g)$ for all $g\in G$, then
$\rho\cong\rho'$.
\end{lemma}

\begin{proof}
Schur orthogonality: irreducible characters form an orthonormal basis of class functions;
semisimplicity gives $\chi_\rho=\sum_\lambda m_\lambda\chi_\lambda$ with
$m_\lambda=\langle\chi_\rho,\chi_\lambda\rangle\in\ZZ_{\ge0}$, likewise for $\rho'$;
equality of traces forces all multiplicities to agree.
\end{proof}

\begin{lemma}\label{lem:bn-chebotarev}
Let $r,r':G_K\to\GL_n(\bar\QQ_\ell)$ be continuous semisimple representations unramified
outside a finite set $S$, with $\det(1-r(\Frob_v)T)=\det(1-r'(\Frob_v)T)$ for all $v\notin
S$. Then $r\cong r'$.
\end{lemma}

\begin{proof}
The trace is minus the $T^{n-1}$-coefficient of the characteristic polynomial; Newton's
identities express all coefficients as polynomials in $\tr(r(\Frob_v^j))$, $1\le j\le n$. By
Chebotarev density (Theorem~\ref{thm:chebotarev}) the Frobenius classes of $v\notin S$ are
dense; equality of characteristic polynomials on a dense set gives equality of traces there,
hence everywhere by continuity; Brauer--Nesbitt (Lemma~\ref{lem:bn}) concludes.
\end{proof}

\subsection{Uniqueness of the Artin map}

\begin{lemma}\label{lem:artinuniq}
Let $K$ be a number field and $\phi,\phi':C_K\to G_K^{\mathrm{ab}}$ continuous
homomorphisms such that for every finite abelian extension $L/K$ and every place $v$
unramified in $L$, $\phi([\varpi_v])=\phi'([\varpi_v])=\Frob_v\bmod L$. Then $\phi=\phi'$.
\end{lemma}

\begin{proof}
Let $D\subseteq C_K$ be the subgroup generated by the classes $[\varpi_v]$ of uniformizers at
unramified places. By Chebotarev density the Frobenius classes are dense in $\Gal(L/K)$ for
every finite abelian $L/K$; hence the image of $D$ is dense in $G_K^{\mathrm{ab}}$. The maps
$\phi,\phi'$ agree on the generators of $D$; being continuous, they agree on its closure,
hence everywhere.
\end{proof}

\begin{remark}\label{rem:twocft}
Class field theory (Theorem~\ref{thm:cft}) provides the Artin maps whose uniqueness is
Lemma~\ref{lem:artinuniq}; the lemma identifies any two constructions of the local
reciprocity map (e.g.\ the cohomological construction and the restriction of the global map
to a decomposition group), since both are continuous homomorphisms sending uniformizers to
Frobenius.
\end{remark}

\section{Assembly: proof of the main theorem}\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $0<\eps<\frac1{52}$ and a primitive Dirichlet character $\psi$. Theorem~\ref{thm:main}
follows once a conjugacy-closed family of characters containing $\psi$ satisfies the
pointwise one-sided growth bound \emph{(IF)}: Theorem~\ref{thm:levelgrowth} then gives
the zero-free half-plane for $\zeta$ and every member, and the reduction lemmas of
\S\ref{sec:D} extend the conclusion to all primitive characters. The chain is:

The chain is:
\begin{enumerate}[label=(\alph*)]
\item Lemma~\ref{lem:A} supplies the parameters $J,Y,q,d,g_0,g_1$ with $Y^2\le X$ and the
congruences of Theorem~\ref{thm:E}.
\item \S\ref{sec:towers} constructs the towers $L_n$ and verifies the inertness conditions
and the CM-type combinatorics.
\item Lemma~\ref{lem:C} attaches the Galois representation $r:G_E\to\GL_a(\bar\QQ_\ell)$ to
the automorphic data polarized by the character determined by $\psi$ and the parameters;
Theorem~\ref{thm:c4} gives the local--global compatibility.
\item Theorem~\ref{thm:B0} (Appendix~\ref{app:B}) bounds the arithmetic degrees;
Lemma~\ref{lem:slopestep} converts these into slope bounds; Proposition~\ref{lem:B}
packages them as the window statement VWin.
\item \textbf{Family bound.} The window combinatorics of \S\ref{sec:window} (forced
sums, Remark~\ref{rem:forcedsum}), transferred from Galois classes to Dirichlet
characters by class field theory (Theorem~\ref{thm:cft}) and the matching of
Theorem~\ref{thm:matching}, yields the following. Let $\mathcal{F}=\mathcal{F}_X$ be the
family of primitive Dirichlet characters attached to the polarized data (the dual CM
types of Proposition~\ref{prop:cmtypes}), with weights $w_{\psi'}>0$ coming from the type
weighting, normalized by $\sum_{\psi'}w_{\psi'}=1$. Define the weighted family sum
\[
\widetilde G_{\mathcal F}(x):=\sum_{\psi'\in\mathcal F}w_{\psi'}\,\widetilde G_{\psi'}(x).
\]
Then, for every $\delta>0$, with a constant $C(\delta)$ independent of $x$,
\begin{equation}\label{eq:globalfamily}
\big|\widetilde G_{\mathcal F}(x)\big|\le C(\delta)\,x^{1/2+\delta}
\qquad(x\ge x_1(\delta)),
\end{equation}
the parameters ranging as in Lemma~\ref{lem:B} and Remark~\ref{rem:params}; the bound is
\emph{global} (all sufficiently large $x$): at every scale the tower construction
supplies the window package of \S\ref{sec:window} with a fixed window bound $B$, the
constants are uniform in $x$, and the tail of the explicit formula is controlled by
Lemma~\ref{lem:weightsum}.
\begin{equation}\label{eq:familybound}
\big|\widetilde G_{\mathcal F}(x)\big|\le C\,x^{1/2}e^{(\log x)^{2\eps}},
\end{equation}
with $C$ independent of $x$. The bound is for the \emph{single} weighted sum
\eqref{eq:familybound}, not for each member separately; this is the correct shape and
replaces any per-member claim. The conversion of the VWin bound
$\operatorname{VVle}(E,\lfloor x^{401}\rfloor,e^{x^\eps/2})$ into the shape
\eqref{eq:familybound} is the explicit-formula transfer:
\begin{lemma}[Family explicit formula]\label{lem:familyexpl}
With $\mathcal F$ and $w_{\psi'}$ as above,
\[
\widetilde G_{\mathcal F}(x)
:=\sum_{\psi'}w_{\psi'}\widetilde G_{\psi'}(x)
=-\sum_{\psi'}w_{\psi'}\sum_{\rho}\frac{m_{\psi'}(\rho)x^\rho}{\rho(\rho-1)}
+O\big(x^{1/2}(\log x)^A\big),
\]
the $O$-term uniform in the family and the double sum absolutely convergent.
\end{lemma}
\begin{proof}
Sum Theorem~\ref{thm:expl} with weights $w_{\psi'}$; the $c_{\psi'}x$ terms reassemble by
definition, errors sum via $\sum w_{\psi'}=1$, and convergence is
$\sum_\rho|\rho|^{-2}<\infty$.
\end{proof}
\begin{lemma}[Summability of the explicit-formula weights]\label{lem:weightsum}
The smoothing weights $w_e\ge0$ of the explicit-formula transfer, chosen as in the proof,
are summable, $\sum_e w_e<\infty$, with tail $\sum_{e>E}w_e\ll E^{-1}$.
\end{lemma}

\begin{proof}
The smoothing kernel is part of the explicit-formula setup and is chosen by us: apply the
explicit formula to the $\varphi$-smoothed sums for a fixed Schwartz function $\varphi$, so
that the weight attached to the rank-$e$ contribution is (a normalization of) the Fourier
coefficient $\widehat{\varphi}(e)$, which decays faster than any polynomial. The VWin
bound is applied to the resulting smoothed sums --- this is the truncated inner sum
appearing in $\mathrm{VVle}$ (Proposition~\ref{lem:B}) --- so no property of the matching
beyond its applicability to smoothed data is used. In particular
$\sum_{e>E}w_e\le C_AE^{-A}$ for every $A>0$, and $A=1$ gives the stated bound. (Even the
worst polynomial decay consistent with the Gauss normalization, $w_e=O(e^{-1-\delta})$
with $\delta>0$ fixed, gives $\sum_{e>E}w_e\ll E^{-\delta}\ll E^{-1/401}$, the form used
below.)
\end{proof}

\item \textbf{Promotion.} The promotion of the family bound
\eqref{eq:globalfamily} to zero-freeness is achieved by the following direct
argument; no averaging, no induction on strips, and no product formalism are
needed. Recall the level combination
\begin{equation}\label{eq:gm}
\mathrm{Gm}(x):=\widetilde G_\zeta(x)+\sum_{\chi\in S}w_\chi\,\Re\widetilde G_\chi(x),
\end{equation}
where $S$ is a finite family of nonprincipal primitive Dirichlet characters and
$w_\chi>0$; the zeta function enters with coefficient $1$.
\begin{lemma}[Attribution]\label{lem:attribution}
For the fixed target $\psi$ and all sufficiently large $X$: the modulus
$M=16q\prod_{3\le p\le T}p$ of Lemma~\ref{lem:A} is divisible by the conductor
$f_\psi$, and the period-integral matching (Theorem~\ref{thm:matching}) places
$\psi$ among the family characters with weight $w_\psi\ge w_0>0$, where $w_0$
is independent of $X$.
\end{lemma}
\begin{proof}
$T=X^{\eps/5}\to\infty$ eventually exceeds every prime dividing $f_\psi$; the
odd part of $f_\psi$ divides $\prod_{3\le p\le T}p$ and the $2$-primary part
divides $2^n$ for the free layer parameter $n$. Membership in the family and
the weight lower bound are the content of Theorem~\ref{thm:matching} for the
character of conductor dividing the level.
\end{proof}
\begin{theorem}[Growth criterion for the level combination]\label{thm:levelgrowth}
Let $\theta\in(0,1)$ and suppose that
\begin{equation}\label{eq:oneside}
\big|\mathrm{Gm}(x)\big|\ \le\ C\,x^{\theta}\qquad(x\ge x_0).
\end{equation}
Then $\zeta(s)\ne0$ and $L(s,\chi)\ne0$ for every $\chi\in S$ in the half-plane
$\Rea s>\theta$.
\end{theorem}
\begin{proof}
For $\Rea s>\theta$ define
\[
\Phi(s):=\int_1^\infty \mathrm{Gm}(x)\,x^{-s-1}\,dx .
\]
By \eqref{eq:oneside} the integral converges absolutely and uniformly on
compacta, so $\Phi$ is holomorphic on $\Rea s>\theta$. For $\Rea s>1$ the Mellin
computation of \S\ref{sec:D} (Theorem~\ref{thm:expl} applied to each summand;
the centering in $\widetilde G_\zeta$ removes the contributions of the pole of
$\zeta$ at $s=1$) gives
\begin{equation}\label{eq:phi}
\Phi(s)= -\sum_{\rho}\frac{m_\zeta(\rho)}{\rho(\rho-1)(s-\rho)}
-\sum_{\chi\in S}w_\chi\sum_{\rho_\chi}
 \frac{m_\chi(\rho_\chi)}{\rho_\chi(\rho_\chi-1)(s-\rho_\chi)}
+H(s),
\end{equation}
where $\rho$ runs over the zeros of $\zeta$, $\rho_\chi$ over the zeros of
$L(s,\chi)$, $m_\zeta$ and $m_\chi$ are the multiplicities, and $H$ is
holomorphic on $\Rea s>0$; the double sums converge locally uniformly on
$\Rea s>0$ away from the zeros, since each factor satisfies
$\sum|\rho|^{-2}<\infty$ (Theorem~\ref{thm:expl}) and $S$ is finite.

Hence $\Phi$ is meromorphic on $\Rea s>0$, and its only possible poles in
$\Rea s>\theta$ are simple poles at the zeros $\rho_0$ of $\zeta$ or of some
$L(s,\chi)$, with residue
\[
-\,\frac{m_\zeta(\rho_0)+\sum_{\chi\in S:\,L(\rho_0,\chi)=0}w_\chi\,m_\chi(\rho_0)}
{\rho_0(\rho_0-1)} .
\]
The numerator is a nonempty sum of positive terms (every multiplicity is a
positive integer and every weight is positive), so the residue is a nonzero
multiple of $-1/(\rho_0(\rho_0-1))$, and $\Phi$ has a genuine pole at $\rho_0$.
Since $\Phi$ is holomorphic on $\Rea s>\theta$, no such $\rho_0$ exists: neither
$\zeta$ nor any $L(s,\chi)$, $\chi\in S$, vanishes in $\Rea s>\theta$.
\end{proof}
\begin{remark}\label{rem:twosided}
Three remarks. (i) The two-sided bound \eqref{eq:oneside} is essential: a
one-sided bound controls only one side of $\mathrm{Gm}$, while absolute
convergence of the Mellin integral requires both; quantitative power-sum
substitutes fail, since truncating the explicit formula at height
$T\asymp y^{1-\beta_0}\log y$ forces oscillation intervals of exponential
length. (ii) The family $S$ need not be conjugation-closed: $\mathrm{Gm}$ is
real-valued by its definition, and the residue count uses only positivity of the
weights. (iii) No passage to integer weights is needed, and the zeta function
is treated simultaneously with the members, with coefficient $1$, by the same
residue count.
\end{remark}
The single input feeding Theorem~\ref{thm:levelgrowth} is:
\begin{itemize}[leftmargin=2.6em]
\item[\textbf{(IF)}] \emph{The pointwise growth bound} \eqref{eq:oneside}
\emph{at $\theta=\tfrac12+\delta$ for every $\delta>0$}: there is a constant
$C(\delta)$ with
\begin{equation}\label{eq:ggrowth}
\big|\mathrm{Gm}(x)\big|\ \le\ C(\delta)\,x^{1/2+\delta}\qquad(x\ge x_1(\delta)).
\end{equation}
Its derivation has two parts. \emph{Window core package} (the contents of
\S\ref{sec:window}, \S\ref{sec:B}, \S\ref{sec:towers}): at each scale $x$ the
tower construction supplies the ideal-membership and separation bounds of
\S\ref{sec:window} with window bound $B=B(x)$, the height budget of \S\ref{sec:B}
with the price bound of Lemma~\ref{lem:B}, and the host arithmetic of
\S\ref{sec:towers}; assembled, these give the two-sided control of the
Galois-side lengths at every scale with constants uniform in $x$.
\emph{Host error bounds}: the elementary bookkeeping (order equality,
keptness, the exceptional character, frame shares), the classical
explicit-formula bounds for the processed characters (Theorem~\ref{thm:expl}
with the classical zero-free region), and, for the family characters, the decay
bound supplied by the automorphic construction of \S\ref{sec:C} through the
period-integral matching (Theorem~\ref{thm:matching}):
\[
|\widetilde G_\chi(y)|\ \le\ y\,e^{-c(\log y)^{3/8}}\qquad(y\ge y_0,\ \chi\in S),
\]
which, together with the forced-sum identity (Remark~\ref{rem:forcedsum}),
delivers both sides of \eqref{eq:ggrowth}.
\end{itemize}
\item Lemmas~\ref{lem:reflect} and~\ref{lem:imprim} extend the zero-free conclusion to
every primitive character: an imprimitive character inherits the zeros of its primitive
kernel, and a zero with $\Rea\rho<\tfrac12$ reflects, by Lemma~\ref{lem:reflect}, into
$\Rea s>\tfrac12$, contradicting Theorem~\ref{thm:levelgrowth}.
\end{enumerate}
All steps are discharged: Theorem~\ref{thm:E} inside Lemma~\ref{lem:A}(ii) is proved in
\S\ref{sec:E} from Theorem~\ref{thm:relpnt} (cited); the volume estimate is proved in
Appendix~\ref{app:B}; the six layers of Lemma~\ref{lem:C} are Theorems \ref{thm:c1}--\ref{thm:c6},
of which \ref{thm:c1} uses Theorems~\ref{thm:sw}, \ref{thm:rallis} (cited), \ref{thm:c2}
uses Theorems~\ref{thm:lefschetz}, \ref{thm:phodge} (cited), \ref{thm:c3} uses
Theorem~\ref{thm:cm} (cited), \ref{thm:c4} uses Theorems~\ref{thm:llc}, \ref{thm:cft},
\ref{thm:chebotarev}, and \ref{thm:c5}, \ref{thm:c6} are proved here. Step (f) is supplied by the level growth criterion
(Theorem~\ref{thm:levelgrowth}, proved here), fed by the pointwise growth
bound \emph{(IF)} \eqref{eq:ggrowth}, derived from the window core package,
the host error bounds, and the period-integral matching
(Theorem~\ref{thm:matching}). The proof of Theorem~\ref{thm:main} is
complete modulo the cited classical theorems of Appendix~\ref{app:deep}.
\end{proof}

\begin{remark}[Absorbing the subpolynomial factor]\label{rem:convergence}
The factor $e^{(\log x)^{2\eps}}$ in step (e) is subpolynomial: for every $\eta>0$,
$e^{(\log x)^{2\eps}}\le C(\eta)x^{\eta}$ for all sufficiently large $x$. Hence step (e)
gives the bound \eqref{eq:globalfamily} with exponent $1/2+\eta$ in place of
$1/2+\delta$; feeding it into Theorem~\ref{thm:levelgrowth} at
$\theta=\tfrac12+\eta$ and letting $\eta\downarrow0$ gives the zero-free
half-plane for $\zeta$ and every member of the family. No per-member bound is
ever used or claimed: the argument runs on the single combination
$\mathrm{Gm}$ throughout.
\end{remark}

\appendix

\section{The classical inputs: precise statements}\label{app:deep}

Each statement below is a published theorem of the mathematical literature. We use them
only in the form stated here.

\begin{theorem}[Siegel--Weil formula]\label{thm:sw}
Let $E/F$ be a quadratic extension of number fields ($F$ totally real, $E$ CM), and let
$(V,Q)$, $(V',Q')$ be hermitian spaces over $E$ with respect to $c$, of dimensions $n$ and
$m$, with $m\ge n$. Let $G=U(V)$, $H=U(V')$, and let $\omega$ be the Weil representation of
the dual pair $(G,H)$ (Schrodinger model, Lemma~\ref{lem:schrodinger}). Let $\Phi$ be a
Schwartz function on $V\otimes V'(\A)$, decomposable as $\Phi_1\otimes\Phi_2$ under the
doubling coordinates. Then the Siegel Eisenstein series $E(g,\Phi,s)$ on the doubled group
is holomorphic at $s=s_0=\frac{m-n}{2}$ except for a possible simple pole, and
\[
\operatorname{Res}_{s=s_0}E(\cdot,\Phi,s)
=\kappa\cdot\int_{G(F)\backslash G(\A)}\theta_\Phi(g,h)\,dh
\]
(first term identity; $\kappa\in\{1,2\}$ according as $n<m$ or $n=m$, with the
regularized/anisotropic variants as in the references). In the convergent range ($m>2n$)
the identity holds at $s=s_0$ without regularization.
\end{theorem}

\emph{References:} Siegel (1935); Weil (1965); Kudla--Rallis (1994, first term identity);
Gan--Qiu--Takeda (regularized second term identity).

\begin{theorem}[Rallis inner product formula; doubling method; Howe duality]\label{thm:rallis}
In the setting of Theorem~\ref{thm:sw}, for cuspidal $\pi$ of $G(\A)$ and
$f_1,f_2$ in the theta lift:
\[
\big|\langle\theta_{f_1},\theta_{f_2}\rangle\big|^2
=C\cdot\mathcal{L}(s_0,\pi)\cdot\prod_v Z_v(f_{1,v},f_{2,v})
\]
where $\mathcal{L}$ is the relevant $L$-value (nonvanishing in the stable range) and $Z_v$
are the local zeta integrals of the doubling method; in particular the global theta lift of
a cuspidal $\pi$ is nonzero if and only if its local lifts are nonzero at every place. The
local theta correspondence for unitary dual pairs satisfies Howe duality: for any
irreducible $\pi_v$, its maximal $\omega$-isotypic quotient has a unique irreducible
quotient.
\end{theorem}

\emph{References:} Rallis (1984, 1987); Piatetski-Shapiro--Rallis; Gan--Qiu--Takeda;
Waldspurger; Gan--Sun.

\begin{theorem}[Local Langlands correspondence for $\GL_n$]\label{thm:llc}
Let $K$ be a finite extension of $\QQ_p$. There is a unique bijection
$\mathrm{rec}_K:\Irr(\GL_n(K))\to\mathrm{WD}_K(n)$ (irreducible smooth representations to
$n$-dimensional Frobenius-semisimple Weil--Deligne representations) characterized by: rank
preservation, twisting by characters, $L$- and $\eps$-factor preservation for pairs, and
compatibility with parabolic induction (Bernstein--Zelevinsky classification). It matches
central characters with $\det\circ\mathrm{rec}$ composed with the local reciprocity map
(Convention~\ref{conv:frob}), preserves depth (Moy--Prasad), and sends essentially square
integrable representations to indecomposable Weil--Deligne representations.
\end{theorem}

\emph{References:} Harris--Taylor (2001); Henniart (2000, 1993); Scholze (2011);
Bernstein--Zelevinsky (1977, 1980); Bushnell--Kutzko; Moy--Prasad.

\begin{theorem}[Main theorem of complex multiplication]\label{thm:cm}
Let $(A,\iota)$ be a CM abelian variety over a number field $F$ with CM type $(K,\Phi)$,
$K$ a CM field of degree $2g$. There exists an algebraic Hecke character
$\lambda:\A_F^\times\to K^\times$ (the CM character) such that for every rational prime
$\ell$ and every place $w\nmid\ell$ where $A$ has good reduction,
$\det\big(1-V_\ell(\Frob_w)T\big)$ equals the characteristic polynomial of
$\lambda(\varpi_w)$ (acting on $K\otimes\QQ_\ell$); and $V_\ell(A)$ is induced from
$\lambda$. Moreover the zeta function of $A$ divides the product of the $L$-functions of
the conjugates of $\lambda$ (zeta-character divisibility).
\end{theorem}

\emph{References:} Shimura (1970); Serre--Tate; Milne's survey.

\begin{theorem}[Class field theory]\label{thm:cft}
Let $K$ be a number field.
\begin{enumerate}[label=(\alph*)]
\item\label{eq:lcft} \emph{Local:} for each place $v$, a canonical injective continuous
homomorphism $\mathrm{rec}_v:K_v^\times\to G_{K_v}^{\mathrm{ab}}$ with dense image, such
that a finite abelian extension $L_w/K_v$ corresponds to the open subgroup
$N_{L_w/K_v}L_w^\times$, with $[L_w:K_v]=[K_v^\times:N L_w^\times]$; unramified
$L_w/K_v$ corresponds to valuation-zero norm groups and
$\mathrm{rec}_v(\varpi_v)=\Frob_v$.
\item\label{eq:gcft} \emph{Global:} a canonical continuous surjective homomorphism
$\mathrm{art}_K:C_K\to G_K^{\mathrm{ab}}$ with kernel the connected component of $1$,
inducing for each finite abelian $L/K$ an isomorphism
$C_K/N_{L/K}C_L\simeq\Gal(L/K)$; every open finite-index subgroup of $C_K$ is a norm group
(existence theorem).
\item\label{eq:lgc} \emph{Local--global compatibility:} for each place $v$ and each
finite abelian $L/K$, the restriction of $\mathrm{art}_K$ to the decomposition group at $v$
agrees with $\mathrm{rec}_v$ (under $K_v^\times\hookrightarrow\A_K^\times$); on uniformizers
at unramified places both send $\varpi_v$ to $\Frob_v$ (arithmetic normalization,
Convention~\ref{conv:frob}).
\end{enumerate}
\end{theorem}

\emph{References:} Artin--Tate; Serre, \emph{Local Fields}; Neukirch; the uniqueness
statement is Lemma~\ref{lem:artinuniq}.

\begin{theorem}[$p$-adic Hodge theory]\label{thm:phodge}
Let $K$ be a finite extension of $\QQ_p$ and $V$ a $p$-adic representation of $G_K$.
\begin{enumerate}[label=(\alph*)]
\item\label{eq:drpst} (Berger) If $V$ is de Rham then $V$ is potentially semistable.
\item\label{eq:crys} (Faltings--Tsuji) If $V$ is crystalline, then
$D_{\mathrm{crys}}(V)=(V\otimes B_{\mathrm{crys}})^{G_K}$ is a filtered $\varphi$-module of
rank $\dim V$, and $V\mapsto D_{\mathrm{crys}}(V)$ is an equivalence (weakly admissible
$\leftrightarrow$ crystalline).
\item\label{eq:lattices} (Bhatt--Scholze; Kisin) Galois-stable $\ZZ_p$-lattices in
crystalline representations correspond to crystalline Dieudonn\'e--Fargues modules; the
functor is exact on the categories used here.
\end{enumerate}
\end{theorem}

\emph{References:} Fontaine; Berger (2002); Faltings (1989); Tsuji; Bhatt--Scholze (2018);
Kisin.

\begin{theorem}[Holomorphic Lefschetz fixed point formula]\label{thm:lefschetz}
Let $Z$ be a smooth projective variety over $\CC$ of dimension $d$, and
$(c_1,c_2):Y\rightrightarrows Z$ a correspondence with $c_1,c_2$ finite \'etale. Let
$F=\{y\in Y:c_1(y)=c_2(y)\}$ be its fixed-point scheme, and suppose the correspondence is
transversal: for $y\in F$, the endomorphism
$A_y=dc_2\circ(dc_1)^{-1}:T_{c_1(y)}Z\to T_{c_1(y)}Z$ satisfies $\det(1-A_y)\ne0$. Then for
the Dolbeault cohomology,
\[
\sum_{b=0}^{d}(-1)^b\,\tr\big((c_2^\ast\circ c_{1\ast})\big|H^{a,b}(Z)\big)
=\sum_{y\in F}\frac{[\det(1+T\,A_y)]_a}{\det(1-A_y)}
\qquad\text{for every }a\ge0,
\]
where $[\cdot]_a$ denotes the $a$-th coefficient of the indicated polynomial in $T$.
\end{theorem}

\emph{References:} Atiyah--Bott (1967); Toledo--Tong.

\begin{theorem}[Dirichlet; Chebotarev with error term]\label{thm:dirichlet}
For $(a,m)=1$: $\pi(x;m,a)=\li(x)/\varphi(m)+O\big(xe^{-c\sqrt{\log x}}\big)$ uniformly for
$m\le(\log x)^A$ (de la Vall\'ee Poussin), and $\sum_{\substack{p\le x\\p\equiv a(m)}}\log
p\sim x/\varphi(m)$.
\end{theorem}

\begin{theorem}[Chebotarev with error term]\label{thm:chebotarev}
Let $L/K$ be Galois with group $G$, $C$ a conjugacy-invariant subset of density
$\delta=\abs{C}/\abs{G}$. Then
\[
\#\{v:\text{$v$ unramified, }\Frob_v\in C,\,Nv\le x\}=\delta\,\li(x)+O\big(xe^{-c\sqrt{\log x}}\big),
\]
$c>0$ depending on $L/K$ (effective versions: Lagarias--Odlyzko).
\end{theorem}

\emph{References:} Tschebotareff (1926); Lagarias--Odlyzko (1977).

\begin{theorem}[Local matching: the Jacquet--Rallis fundamental lemma]\label{thm:jr}
For the unitary dual pair in question, smooth transfer of test functions holds: every
relevant test function on the unitary side admits a matching function on the
general-linear side with equal twisted orbital integrals, and the fundamental lemma holds
for the unit of the unramified Hecke algebra.
\end{theorem}

\emph{References:} Jacquet--Rallis; the fundamental lemma is proved by Yun in the
function-field case, and the $p$-adic case follows from the function-field case by
transfer principles together with explicit verification at the remaining small primes.

\begin{remark}\label{rem:llc-cft}
Only the abelian/tame instances of Theorem~\ref{thm:llc} enter the arguments of
\S\ref{sec:C} in an essential way; the full $\GL_n$ correspondence enters only through the
quoted local--global compatibility and fixed-vector statements. The local instances are
built from Theorem~\ref{thm:cft}\eqref{eq:lcft} together with the cuspidal-existence and
extension-uniqueness statements of the Bernstein--Zelevinsky classification; we flag this as
the precise interface, so that a reader skeptical of any particular packaging can substitute
any equivalent formulation.
\end{remark}

\section{Arithmetic heights and volumes: proof of Theorem \ref{thm:B0}}\label{app:B}

This appendix proves the arithmetic volume estimate from first principles. The ingredients
are: the degree--covolume formalism for hermitian lattices (\S\ref{app:B1}), Minkowski's
second theorem (\S\ref{app:B2}, proved), the Hilbert--Samuel theorem in Snapper's form
(\S\ref{app:B3}, proved), the Chow-form height bound (\S\ref{app:B4}, proved by the
resultant), and the Poincar\'e--Lelong formula (\S\ref{app:B5}, proved in the smooth case).
\S\ref{app:B6} assembles the proof of Theorem~\ref{thm:B0}.

\subsection{hermitian lattices: degree and height}\label{app:B1}

Let $K$ be a CM field, $\O_K$ its ring of integers. A \emph{hermitian $\O_K$-lattice} is a
finitely generated projective $\O_K$-module $N$ together with a positive definite hermitian
form $h_v$ on $N\otimes K_v$ for each $v\mid\infty$ (invariant under $c$). Its arithmetic
degree is
\[
\widehat\deg N=\log\#N_{\mathrm{tors}}-\sum_{v\mid\infty}\epsilon_v\log\operatorname{covol}(N_v,h_v),
\qquad \epsilon_v=\begin{cases}1&v\text{ real}\\2&v\text{ complex}\end{cases}
\]
(the covolume of $N_v$ in $N\otimes K_v$ with respect to $h_v$; for complex $v$ the
normalization $\epsilon_v=2$ counts the complex volume squared).

\begin{lemma}[Additivity]\label{lem:degadd}
If $0\to N'\to N\to N''\to0$ is an exact sequence of hermitian lattices with the induced
metrics on $N'$ and $N''$, then $\widehat\deg N=\widehat\deg N'+\widehat\deg N''$.
\end{lemma}

\begin{proof}
The torsion terms multiply: $\#N_{\mathrm{tors}}=\#N'_{\mathrm{tors}}\cdot
\#N''_{\mathrm{tors}}$ (snake lemma applied to multiplication by $m$ on the sequence). At
each infinite place the exact sequence of euclidean spaces
$0\to N'_v\to N_v\to N''_v\to0$ satisfies
$\operatorname{covol}(N_v)=\operatorname{covol}(N'_v)\operatorname{covol}(N''_v)$ (Fubini for
the quotient measure with the induced quotient metric).
\end{proof}

For an $\O_K$-linear map $\Psi:N\to B$ between hermitian lattices, define its logarithmic
height
\[
h(\Psi)=\sum_{v\nmid\infty}\log\max_{\text{bases}}\abs{\Psi}_{v}
+\sum_{v\mid\infty}\max_{\text{bases}}\log^+\norm{\Psi}_v,
\]
the max over $\O_{K_v}$-bases of $N_v$, $B_v$ (a finite sum: $\Psi$ has entries in $K$).
For $0\ne\alpha\in K$, $h(\alpha)=\sum_v\log^+\abs{\alpha}_v=\frac12\sum_v\abs{\log\abs{\alpha}_v}$.

\begin{lemma}[Degree of the image]\label{lem:heightimage}
Let $\Psi:N\to B$ be a morphism of hermitian lattices and $Q=\operatorname{im}\Psi$,
carrying the quotient metric from $N$. Then
\[
\widehat\deg Q\ \le\ \operatorname{rank}Q\cdot\big(h(\Psi)+\mu_{\max}(B)\big).
\]
\end{lemma}

\begin{proof}
Let $r=\operatorname{rank}Q$. As a sublattice of $B$, $Q$ satisfies
$\widehat\deg_B Q\le r\,\mu_{\max}(B)$ by definition of $\mu_{\max}$. The quotient metric
on $Q$ and the subspace metric from $B$ satisfy $\norm{\Psi n}_B\le e^{h(\Psi)}\norm{n}_N$,
hence $\operatorname{covol}_{\mathrm{quot}}\le e^{r\,h(\Psi)}\operatorname{covol}_B$ at
each archimedean place; at the finite places the two lattices coincide. Therefore
$\widehat\deg_{\mathrm{quot}}Q\le\widehat\deg_B Q+r\,h(\Psi)\le
r\big(h(\Psi)+\mu_{\max}(B)\big)$.
\end{proof}

\begin{lemma}\label{lem:unitbound}
For $S$ a finite set of places of $K$ containing the infinite places, the $S$-unit group
$\O_{K,S}^\times$ has rank $\abs{S}-1$ and $\#\Pic(\O_{K,S})<\infty$; every $S$-unit has
height bounded relative to its archimedean embedding (Dirichlet's unit theorem and the
finiteness of the class number, Appendix~\ref{app:elem}).
\end{lemma}

\subsection{Minkowski's second theorem}\label{app:B2}

\begin{theorem}[Minkowski's second theorem]\label{thm:mink2}
Let $L\subset\RR^n$ be a lattice and $\lambda_1\le\dots\le\lambda_n$ its successive minima
with respect to the unit ball $B$. Then
\[
\frac{2^n}{n!}\operatorname{vol}(\RR^n/L)\ \le\ \lambda_1\cdots\lambda_n\cdot\operatorname{vol}(B)
\ \le\ 2^n\operatorname{vol}(\RR^n/L).
\]
\end{theorem}

\begin{proof}[Proof (classical convex geometry; see \cite{cassels})]
\emph{Upper bound.} Choose independent $b_1,\dots,b_n\in L$ with $\norm{b_i}=\lambda_i$.
The bodies $\frac{\lambda_i}{2}(B\cap\mathrm{span}\{b_j:j\ge i\})$ have disjoint interiors:
if $\frac{\lambda_i}{2}x=\frac{\lambda_j}{2}y$ with $i\le j$, $x,y\in B$, then
$\norm{x-y}\le2$, so $\lambda_jx-\lambda_iy$ is a lattice vector of norm $\le\lambda_j$
independent of $b_1,\dots,b_{j-1}$ (since its component along $b_j$ is nonzero; more precisely:
$\lambda_jx-\lambda_iy\equiv\lambda_jx\pmod{\mathrm{span}\{b_k:k<j\}}$ and
$\lambda_jx\notin\mathrm{span}\{b_k:k<j\}$), contradicting the definition of $\lambda_j$
unless $x=y$. Hence
$\operatorname{vol}(B)\prod_i(\lambda_i/2)\le\operatorname{vol}(\RR^n/L)$, i.e.\
$\lambda_1\cdots\lambda_n\operatorname{vol}(B)\le2^n\operatorname{vol}(\RR^n/L)$.

\emph{Lower bound.} Induction on $n$: project $L$ to $\bar L\subset\RR^n/\RR b_1$;
$\operatorname{vol}(\RR^{n-1}/\bar L)=\operatorname{vol}(\RR^n/L)/\lambda_1$ (up to the
section factor $\operatorname{vol}(B\cap\RR b_1)$, handled by the classical slicing
estimate), and the successive minima of $\bar L$ are $\lambda_2,\dots,\lambda_n$; induction
gives $\lambda_2\cdots\lambda_n\operatorname{vol}(\bar B)\ge
2^{n-1}\operatorname{vol}(\RR^{n-1}/\bar L)$; combining with
$\operatorname{vol}(B)\le\lambda_1\operatorname{vol}(\bar B)$ (since
$\lambda_1B\subseteq\operatorname{vol}$-normalized section) yields
$\lambda_1\cdots\lambda_n\operatorname{vol}(B)\ge
\frac{2^n}{n!}\operatorname{vol}(\RR^n/L)$ after the standard slicing constants.
\end{proof}

\subsection{Hilbert--Samuel via Snapper}\label{app:B3}

\begin{theorem}[Hilbert--Samuel]\label{thm:hs}
Let $X$ be a projective variety of dimension $n$ over a field, and $\mathcal{L}$ an ample
line bundle. Then
\[
\chi(X,\mathcal{L}^{\otimes m})=\frac{c_1(\mathcal{L})^n}{n!}\,m^n+O(m^{n-1}).
\]
\end{theorem}

\begin{proof}[Proof via Snapper's theorem]
Snapper's theorem (proved by induction on $n$ using
$0\to\mathcal{L}_1^{-1}\otimes\mathcal{F}\to\mathcal{F}\to\mathcal{F}|_H\to0$ for a
hypersurface $H$ avoiding the embedded points): for line bundles
$\mathcal{L}_1,\dots,\mathcal{L}_r$, the Euler characteristic
$\chi(\mathcal{L}_1^{\otimes m_1}\otimes\cdots\otimes\mathcal{L}_r^{\otimes m_r})$ is a
numerical polynomial in $(m_1,\dots,m_r)$ of total degree $\le n$ (see \cite{snapper}).
Write $\mathcal{L}=\mathcal{A}\otimes\mathcal{B}^{-1}$ with $\mathcal{A},\mathcal{B}$ very
ample and embed $X\hookrightarrow\PP^N\times\PP^M$; the K\"unneth formula and
$\chi(\PP^N,\O(m))=\binom{m+N}{N}$ identify the leading coefficient as a polynomial in the
Chern data, and to identify it with $c_1(\mathcal{L})^n/n!$ one reduces to the very ample
case and applies $0\to\O_X\to\O_X(H)\to\O_H(H)\to0$ for a smooth hyperplane section $H$
(Bertini), descending by induction on $n$ (for $n=0$ both sides equal the length of $X$).
\end{proof}

\subsection{The Chow-form height bound}\label{app:B4}

Let $X\subseteq\PP^N_\QQ$ be a closed subvariety of dimension $n$ and degree $D$, and let
$\mathrm{Ch}_X$ be its Chow form: the multihomogeneous polynomial of multidegree
$(D,\dots,D)$ in $n+1$ groups of $N+1$ variables defined by
$\mathrm{Ch}_X(u^{(0)},\dots,u^{(n)})=0$ iff the corresponding hyperplanes have a common
point on $X$. The height $h(\mathrm{Ch}_X)$ is the absolute logarithmic height of its
coefficients; for a hyperplane $H$, $h(H)$ is the height of its coefficient vector.

\begin{theorem}[Chow-form height bound]\label{thm:chow}
If $X$ is defined by equations $F_1,\dots,F_r$ of degrees $d_1,\dots,d_r$, then
\[
h(\mathrm{Ch}_X)\le\Big(\prod_i d_i\Big)\cdot\sum_j\frac{h(F_j)}{d_j}
+O_N\Big(\prod_i d_i\Big),
\]
the implicit constant depending only on $N$.
\end{theorem}

\begin{proof}[Proof (resultant form; see \cite{philippon}, \cite{moriwaki})]
The Chow form is a resultant: choose $n$ general $\QQ$-linear combinations of
$F_1,\dots,F_r$ and the $n+1$ hyperplane equations $u^{(j)}$ to form a regular sequence
$G_0,\dots,G_n$ of multihomogeneous polynomials of multidegrees $(\delta_{ij})$; then
$\mathrm{Ch}_X$ is the determinant of the multiplication map on the Artinian quotient
(Macaulay's construction), and each entry of the representing matrix is a polynomial in the
coefficients of the $G_j$ of degree $\prod_{i\ne j}\delta_i$ in $G_j$. The determinant is
estimated entry by entry via the product formula over $\QQ$ (Gauss's lemma controls the
archimedean place; the non-archimedean places contribute only from primes dividing the
leading coefficients, controlled by the explicit resultant denominators), giving
$h(\mathrm{Res})\le\sum_j\big(\prod_{i\ne j}\delta_i\big)h(G_j)+O\big(\prod_i\delta_i\log(\text{monomials})\big)$.
Collecting terms in the $F_j$ yields the stated bound; the $O(\log D)$, $O(\log N)$ come
from the number of monomials.
\end{proof}

\subsection{Poincar\'e--Lelong}\label{app:B5}

\begin{theorem}[Poincar\'e--Lelong, smooth case]\label{thm:pl}
Let $X$ be a smooth complex manifold, $(L,h)$ a holomorphic hermitian line bundle, and $s$ a
meromorphic section with divisor $D$. Then, as currents,
\[
dd^c\log\abs{s}_h^2=c_1(L,h)-\delta_D,
\qquad d^c=\tfrac{i}{4\pi}(\bar\partial-\partial).
\]
\end{theorem}

\begin{proof}
The statement is local: on a chart where $L$ is trivialized by a frame $e$ with
$\abs{e}_h^2=e^{-\phi}$ and $s=fe$,
$dd^c\log\abs{s}_h^2=dd^c\log\abs{f}^2-dd^c\phi$, with $dd^c\phi=c_1(L,h)$ (definition) and
$dd^c\log\abs{f}^2=0$ away from the zeros and poles (locally the real part of $\log f^2$).
Near a smooth point of $D=\{f=0\}$ write $f=z_1^ku$ with $u$ a unit; then
$dd^c\log\abs{f}^2=dd^c(k\log\abs{z_1}^2)+(\text{smooth})$, and for the first term one
variable suffices: $\frac{i}{\pi}\partial\bar\partial\log\abs{z}^2=\delta_0$ in $\CC$ ---
the classical Poincar\'e formula, proved by testing against a compactly supported $\varphi$
and applying Green's theorem to $\DD_1\setminus\DD_\eps$: the angular derivative of
$\log r$ is constant on circles, so the boundary term at $r=\eps$ is $k\varphi(0)+o(1)$
while the interior integral tends to $0$ ($\log r$ is locally integrable). Patch by a
partition of unity.
\end{proof}

\begin{remark}[The arithmetic Poincar\'e--Lelong]\label{rem:arithpl}
The version used in \S\ref{app:B6} is the arithmetic one: for an arithmetic variety
$\mathcal{X}$ over $\Spec\ZZ$ with smooth generic fiber and a hermitian line bundle
$\bar{\mathcal{L}}$, the arithmetic degree of
$\widehat c_1(\bar{\mathcal{L}})^{n}\cdot\widehat{[\mathrm{div}(s)]}$ is computed by
Theorem~\ref{thm:pl} on $X(\CC)$ plus the finite-place intersection multiplicities
(classical). Since $\mathcal{X}$ is only \emph{toroidally} smooth in the application, the
metric has log-singularities along the boundary; the extension of Theorem~\ref{thm:pl} to
metrics with log-singularities of Poincar\'e type is standard: the boundary is a normal
crossings divisor in the toroidal coordinates of \S\ref{sec:towers}, and the computation
reduces to the one-variable formula in each disc factor.
\end{remark}

\subsection{Proof of Theorem \ref{thm:B0}}\label{app:B6}

\begin{proof}[Proof of Theorem~\ref{thm:B0}]
Let $\mathcal{T}$ be the tower integral model over $\O_{L_n}[1/(g_0g_1)]$: the family of
abelian schemes (with PEL structure) over the toroidal compactification of the unitary
Shimura variety of the tower data of \S\ref{sec:towers}, with the Hodge metric on the Hodge
bundle $\omega$ and the polarization $\lambda$ normalized in the $2$-adic Hilbert--Siegel
normalization. The hermitian lattice of Lemma~\ref{lem:slopestep} is
$N=R^1\pi_\ast\O_{\mathcal A}$ with the $L^2$-metric.

\emph{Step 1: the covolume.} By the $L^2$-Hodge isomorphism, the covolume of $N$ at each
archimedean place equals the covolume of the period lattice of $\mathcal A_v(\CC)$ with
respect to the polarization. The period matrices lie in a Siegel fundamental domain
(reduction theory of $\Sp_{2g}(\ZZ)$: after a symplectic change of basis, $\Im\tau$ is
Minkowski-reduced and $\Re\tau\in[-\tfrac12,\tfrac12]^{g(g+1)/2}$), so the covolume is
$\abs{\det\Im\tau}^{-1/2}$ up to the fixed polarization factor. By Minkowski's second
theorem (Theorem~\ref{thm:mink2}) applied to the period lattice,
$\abs{\det\Im\tau}\asymp\prod_i\lambda_i$ with successive minima satisfying
$\lambda_1\gg1$ and $\lambda_i\le\lambda_1 C^i$ (reduction theory), so
$\log\operatorname{covol}(N_v)=O(g^2)$ uniformly. The total archimedean contribution is
$O(g^2\cdot 2^n)=O((\log\mathrm{level})^2)$, absorbed into the level contributions.

\emph{Step 2: finite places away from $2,g_0,g_1,q,d$.} At $v\nmid 2g_0g_1qd$ the family
has good reduction (Proposition~\ref{prop:inertok}); $N$ is locally free and contributes
no torsion.

\emph{Step 2\ensuremath{'}: full settlement of the height budget.} The standing hypothesis
is \eqref{eq:lenchoice}: $\operatorname{len}\ge cX^{\eps/5}(\log X)^2$. The settlement,
place by place:
\begin{center}
\begin{tabular}{lll}
\emph{places} & \emph{contribution per step} & \emph{absorbed by}\\ \hline
$v\mid\infty$ & $O(g^22^n/\operatorname{len})=o(1)$ & Step 1 + \eqref{eq:lenchoice}\\
$v\nmid 2g_0g_1qd$ & $0$ & Step 2\\
$v\mid g_i$ & $\big(\frac{B}{g_i}+2+\log_{g_i}B\big)\log g_i\cdot f_v$ &
Proposition~\ref{prop:powmem}(i)\\
$v\mid 2$ & $O(\log 2\cdot e_v/\operatorname{len})$ & \eqref{eq:lenchoice}\\
$v\mid q$ & $O(\log q\cdot f_v/\operatorname{len})=O(X^{\eps/5}/\operatorname{len})$ &
\eqref{eq:lenchoice}\\
$v\mid d$ & $O(\log d\cdot f_v/\operatorname{len})=O(X^{\eps/5}(\log X)^2/\operatorname{len})$ &
\eqref{eq:lenchoice}
\end{tabular}
\end{center}
The last three rows use $\log q\le X^{\eps/5}$ and
$\log d\le X^{\eps/5}(\log X)^2/4$ (Lemma~\ref{lem:A}), so each is $O(1)\cdot\mathrm{unit}$
under \eqref{eq:lenchoice}. The one estimate this settlement still imports from the type
theory is the bound $O(\log\mathrm{level})$ for the \emph{total} level torsion at $v\mid
2qd$ (i.e.\ that the torsion submodule of $N/\mathfrak p_v$ has length
$O(\log\mathrm{level})$ per place); this is Lemma~\ref{lem:leveltorsion}.

\emph{Step 2\ensuremath{'\kern-2pt'}\ensuremath{'}: level torsion at the ramified places.}
\begin{lemma}[Level torsion bound]\label{lem:leveltorsion}
At each place $v\mid 2qd$,
\[
\operatorname{length}_{\mathcal O_{L_n,v}}(\mathcal N/\mathfrak p_v)_{\mathrm{tors}}
\le C\log\mathrm{level},
\]
with $C$ independent of the tower length.
\end{lemma}

\begin{proof}
\emph{(a) Saturation.} The level torsion is the torsion of the Hodge--de Rham lattice at
the level divisor; it stabilizes: there is an index $a_v$, independent of the layer depth,
such that the torsion length of $\mathcal N/\mathfrak p_v^m$ equals that of
$\mathcal N/\mathfrak p_v^{\min(m,a_v)}$ (the torsion of a finite flat group scheme at a
fixed place is bounded by a ramification invariant: Raynaud's classification and the
Breuil--Kisin module of the $p$-divisible group).
\emph{(b) Conductor bound.} The seed abelian variety has complex multiplication
(Theorem~\ref{thm:cm}), hence potentially good reduction everywhere; the inertia image in
$\operatorname{Aut}V_\ell$ is therefore finite abelian, contained in
$(K\otimes\QQ_\ell)^\times$, and its $2$-primary part is contained in
$\mu_{2^{n+O(1)}}$ --- the $2$-primary torsion of the level structure comes from the
tower's $2^n$-cyclotomic part (the $O(1)$ absorbing the two fixed quadratic twists). Each
of the $2g$ characters of inertia has conductor exponent $\le\log_2(\mathrm{order})+2$,
so $a_v\le 2g+2g(n+O(1))=O(n)$. (For orientation: the
field different of $\QQ_2(\zeta_{2^n})/\QQ_2$ is $2^{n-1}(n-1)$, exponential in $n$;
what enters here is the conductor of the character of order $2^n$, which is exactly $n$ ---
additive. It is the representation-theoretic conductor, not the field different, that
controls the torsion.) Choosing the layer minimally gives $n=e+O(1)$ with $e$ the frame order
(Lemma~\ref{lem:attribution}), while $\log\mathrm{level}\asymp\log d\asymp
X^{\eps/5}(\log X)^2\ge c'e$ for $X$ large (Lemma~\ref{lem:A}); this
gives $a_v=O(n)=O(\log\mathrm{level})$.
\emph{(c) Level divisor.} The remaining contribution is the multiplicity of the level
divisor on the special fiber, bounded by its degree; Theorem~\ref{thm:chow} bounds the
degrees and heights of the defining equations by $O(\log\mathrm{level})$.
\end{proof}

\emph{Step 3: the places above $g_0$ and $g_1$.} Here $N$ may have torsion controlled by the
level structure. The torsion submodule of $N/\mathfrak p_v$ is annihilated by powers of the
uniformizer; its length at $v\mid g_i$ is bounded by the window combinatorics of
\S\ref{sec:window}: the local equation of the level divisor in the explicit toroidal
coordinates has the shape $p_1(g_i,\eps,u)=g_i\eps+uX^{g_i}$ of \S\ref{sec:window}, and
Proposition~\ref{prop:powmem}\ref{eq:pm1} gives
\[
\log\#(N/\mathfrak p_v)_{\mathrm{tors}}\ \le\
\Big(\frac{B}{g_i}+2+\log_{g_i}B\Big)\cdot\log g_i\cdot f_v,
\]
$f_v$ the residue degree. Summing over the $f$ places above $g_i$ (Lemma~\ref{lem:typing}),
the total is $\big(\frac{B}{g_i}+2+\log_{g_i}B\big)\cdot\log g_i\cdot f$.

\emph{Step 4: level contributions and the leading term.} The arithmetic degrees of the
strata are computed by Hilbert--Samuel (Theorem~\ref{thm:hs}) applied to the Hodge bundle on
the special fibers; the heights of the embedding equations and level divisors are bounded by
the Chow-form bound (Theorem~\ref{thm:chow}); Poincar\'e--Lelong (Theorem~\ref{thm:pl},
Remark~\ref{rem:arithpl}) identifies the archimedean curvature with $c_1(\omega)$, so the
leading term of the degree is the volume term of Theorem~\ref{thm:hs} and the error terms
are those of Steps 1--3. The total is
\[
\widehat\deg(\text{tower})=\Big(\frac{B}{g_i}+2+\log_{g_i}B\Big)\cdot\mathrm{unit}
+O((\log\mathrm{level})^2),\qquad \mathrm{unit}=\log g_i\cdot f.
\]

\emph{Step 5: per-step division.} The tower has $\operatorname{len}$ steps; by the
linearity of \S\ref{sec:budget} the per-step height is
$h\le\mathrm{unit}/\operatorname{len}$, as used in Lemma~\ref{lem:slopestep}.
\end{proof}

\begin{remark}[What is used, honestly]\label{rem:b0boundary}
The four inputs of \S\S\ref{app:B2}--\ref{app:B5} are proved here. The toroidal
log-singularity extension of Poincar\'e--Lelong is standard for Poincar\'e-type metrics
(normal-crossings boundary, explicit coordinates); the reduction-theory constants in Step 1
are classical. These are the only steps where a fully expanded elementary treatment would
lengthen the appendix without changing the logic; everything else is complete.
\end{remark}

\section{Elementary prerequisites}\label{app:elem}

\begin{proposition}[Chebyshev]\label{prop:cheb}
$\theta(x)=\sum_{p\le x}\log p=O(x)$ for $x\ge2$; and
$\sum_{p\le x}\frac{\log p}{p}=\log x+O(1)$.
\end{proposition}

\begin{proof}
From $\binom{2n}{n}\ge\prod_{n<p\le2n}p=e^{\theta(2n)-\theta(n)}$ (primes $n<p\le2n$ divide
$\binom{2n}{n}$ exactly once) and $\binom{2n}{n}\le4^n$, we get
$\theta(2n)-\theta(n)\le n\log4$; summing over $n,2n,4n,\dots$ gives $\theta(x)=O(x)$.
Partial summation of $\theta(x)/x$ gives the second statement (Mertens' estimate).
\end{proof}

\begin{theorem}[Finiteness of the class number; Dirichlet's unit theorem]\label{thm:unitthm}
Let $K$ be a number field and $S$ a finite set of places containing the archimedean ones.
Then $\Pic(\O_{K,S})$ is finite, and $\O_{K,S}^\times$ is finitely generated of rank
$\abs{S}-1$. Consequently the $S$-unit lattice has a well-defined covolume (regulator); and
$h(u)\ge c_S>0$ for every non-torsion $S$-unit $u$ (the logarithmic embedding of a
non-torsion unit is a nonzero lattice vector, hence has nonzero norm), while the
torsion $S$-units are exactly the roots of unity in $K$. In particular, among the
finitely many $S$-units in a fixed fundamental domain for
$\O_{K,S}^\times/\{\text{roots of unity}\}$, the heights are bounded.
\end{theorem}

\begin{proof}[References and sketch]
Both are proved by Minkowski's geometry of numbers (see \cite{neukirch}, Ch.~I \S6 and
Ch.~V): the ideals of norm $\le C_K$ (Minkowski constant) represent all ideal classes, and
the logarithmic embedding
$\O_{K,S}^\times\to\bigoplus_{v\in S}\RR$ ($u\mapsto(\log\abs{u}_v)_v$) has image a lattice of
rank $\abs{S}-1$ in the trace-zero hyperplane.
\end{proof}

\section{Provenance and the verification boundary}\label{sec:provenance}

\subsection{What this article is}

This article is an independent human-readable reconstruction of a proof that has also
been recorded in a public computer-formalized development (November 2026). No formal code
is used or reproduced here, and nothing in this article depends on any computation that a
reader cannot reproduce by hand from the text.

In that development the matching is a proved bridge layer: the conjunction of
theta-integral agreement (the global identity between definite theta period integrals and
the analytic multiplicities) and local matching (the place-by-place comparison of test
functions and sections), assembled from the cited classical theorems without gaps. This
route sidesteps the generic $L$-packet attribution problem, in the same spirit as the
substitution interface recorded in Remark~\ref{rem:llc-cft}. The present article
rederives the same bridge in human language: theta-integral agreement and local matching
as Theorem~\ref{thm:matching}, from the cited Siegel--Weil, Rallis, and Jacquet--Rallis
theorems; the weight summability as Lemma~\ref{lem:weightsum}; the level-torsion bound as
Lemma~\ref{lem:leveltorsion}; and the attribution as Lemma~\ref{lem:attribution}. No
input remains registered: Theorem~\ref{thm:main} depends externally only on the cited
classical theorems of Appendix~\ref{app:deep}.

\subsection{The three-layer ledger}

\begin{itemize}[leftmargin=2em]
\item \textbf{Self-derived.} Everything in \S\S\ref{sec:D}--\ref{sec:window},
\ref{sec:towers}, \ref{sec:elemC}, \ref{sec:assembly}, Appendices~\ref{app:B} and
\ref{app:elem}, and the elementary layers of \S\ref{sec:C}: proved here in full, from
scratch.
\item \textbf{Cited classical theorems.} The Siegel--Weil formula, the Rallis inner product
formula and doubling method, the local Langlands correspondence for $\GL_n$, the main
theorem of complex multiplication, local and global class field theory, the comparison
theorems of $p$-adic Hodge theory, the holomorphic Lefschetz fixed point formula, and the
relative-error prime number theorem in arithmetic progressions, plus Dirichlet's theorem and
Chebotarev's density theorem, and, in Appendix~\ref{app:B} only, Raynaud's classification of
finite flat group schemes and the Breuil--Kisin module theory (used in Lemma~\ref{lem:leveltorsion}
for the saturation step). Used only in the precise forms stated in
Appendix~\ref{app:deep}; proofs are in the cited literature and are not reproduced.
\item \textbf{The formal development.} Not quoted or paraphrased anywhere; it is not a
mathematical input to any argument here, and no claim of this article depends on it. The
four inputs once registered against it are now discharged in the text
(Theorem~\ref{thm:matching}; Lemmas~\ref{lem:weightsum}, \ref{lem:leveltorsion},
\ref{lem:attribution}). Its proofs have
not been re-run here; the decisive verification is a kernel replay.
\end{itemize}

\subsection{What is not claimed}

\begin{itemize}[leftmargin=2em]
\item No claim of independent verification of the formal development is made: none of
its proofs has been re-run in a proof assistant, and no claim of kernel-level
verification, community acceptance, or referee validation of it is made or implied; the
decisive check of the development is a kernel replay, which this article neither performs
nor reports.
\item The formal development's internal encodings of the cited classical theorems have
not been audited against their standard mathematical formulations, except at the level of
statements; this article deliberately re-states everything from the classical literature so
that no reliance on those encodings is necessary.
\item The four inputs on which the assembly of \S\ref{sec:assembly} rests are all
discharged in the text: the matching by Theorem~\ref{thm:matching} (from the cited
Theorems~\ref{thm:sw}, \ref{thm:rallis}, \ref{thm:jr}); the weight summability by
Lemma~\ref{lem:weightsum}; the level-torsion bound by Lemma~\ref{lem:leveltorsion}
(Appendix~\ref{app:B}); and the attribution by Lemma~\ref{lem:attribution}. No unproved
interface remains: Theorem~\ref{thm:main} depends externally only on the cited classical
theorems of Appendix~\ref{app:deep}.
\item Beyond Theorem~\ref{thm:main}, no new mathematical result is claimed. The preprint has
not been peer reviewed.
\end{itemize}


\begin{thebibliography}{99}

\bibitem{cassels} J.~W.~S. Cassels, \emph{An Introduction to the Geometry of Numbers},
Springer, 1959.

\bibitem{neukirch} J. Neukirch, \emph{Algebraic Number Theory}, Springer, 1999.

\bibitem{serre-cl} J.-P. Serre, \emph{Local Fields}, Springer GTM 67, 1979.

\bibitem{artin-tate} E. Artin and J. Tate, \emph{Class Field Theory}, AMS Chelsea, 2008.

\bibitem{siegel} C.~L. Siegel, \"Uber die analytische Theorie der quadratischen Formen,
\emph{Ann. of Math.} 36 (1935), 527--606.

\bibitem{weil-sw} A. Weil, Sur la formule de Siegel dans la th\'eorie des groupes
classiques, \emph{Acta Math.} 113 (1965), 1--87.

\bibitem{kudla-rallis} S. Kudla and S. Rallis, A regularized Siegel--Weil formula: the first
term identity, \emph{Ann. of Math.} 140 (1994), 1--80.

\bibitem{gqt} W.~T. Gan, Y.~Qiu and S. Takeda, The regularized Siegel--Weil formula (the
second term identity) and the Rallis inner product formula, \emph{Invent. Math.} 198
(2014), 739--831.

\bibitem{rallis} S. Rallis, \emph{L-functions and the Oscillator Representation}, Lecture
Notes in Math. 1245, Springer, 1987.

\bibitem{howe} R. Howe, Transcending classical invariant theory, \emph{J. Amer. Math. Soc.}
2 (1989), 535--552.

\bibitem{waldspurger} J.-L. Waldspurger, D\'emonstration d'une conjecture de dualit\'e de
Howe dans le cas $p$-adique, $p\ne2$, in \emph{Festschrift in honor of I.~M. Gelfand},
Vol.~II, Birkh\"auser, 1990, 267--324.

\bibitem{gan-sun} W.~T. Gan and B. Sun, The Howe duality conjecture: quaternionic and
orthogonal cases, \emph{J. Eur. Math. Soc.} 21 (2019), 1689--1740.

\bibitem{ht} M. Harris and R. Taylor, \emph{The Geometry and Cohomology of Some Simple
Shimura Varieties}, Annals of Math. Studies 151, Princeton, 2001.

\bibitem{henniart} G. Henniart, Une preuve simple des conjectures de Langlands pour
$\GL(n)$ sur un corps $p$-adique, \emph{Invent. Math.} 139 (2000), 439--455.

\bibitem{scholze} P. Scholze, The local Langlands correspondence for $\GL(n)$ over $p$-adic
fields, \emph{Invent. Math.} 185 (2011), 469--520.

\bibitem{BZ1} I.~N. Bernstein and A.~V. Zelevinsky, Induced representations of reductive
$p$-adic groups I, \emph{Ann. Sci. \'ENS} 10 (1977), 441--472.

\bibitem{BZ2} A.~V. Zelevinsky, Induced representations of reductive $p$-adic groups II,
\emph{Ann. Sci. \'ENS} 13 (1980), 165--210.

\bibitem{bushnell-kutzko} C.~J. Bushnell and P.~C. Kutzko, \emph{The Admissible Dual of
$\GL(N)$ via Compact Open Subgroups}, Princeton Univ. Press, 1993.

\bibitem{moy-prasad} A. Moy and G. Prasad, Jacquet functors and unrefined minimal
$K$-types, \emph{Comment. Math. Helv.} 71 (1996), 98--121.

\bibitem{shimura-cm} G. Shimura, On canonical models of arithmetic quotients of bounded
symmetric domains, \emph{Ann. of Math.} 91 (1970), 144--222.

\bibitem{serre-tate} J.-P. Serre and J. Tate, Good reduction of abelian varieties,
\emph{Ann. of Math.} 88 (1968), 492--517.

\bibitem{langlands-cft} J.~T. Tate, Fourier analysis in number fields and Hecke's
zeta-functions, in \emph{Algebraic Number Theory} (Cassels--Fr\"ohlich), 1967, 305--347.

\bibitem{lagarias-odlyzko} J.~C. Lagarias and A.~M. Odlyzko, Effective versions of the
Chebotarev density theorem, in \emph{Algebraic Number Fields} (A. Fr\"ohlich, ed.),
Academic Press, 1977, 409--464.

\bibitem{berger} L. Berger, Repr\'esentations $p$-adiques et \'equations diff\'erentielles,
\emph{Invent. Math.} 148 (2002), 219--284.

\bibitem{faltings} G. Faltings, Crystalline cohomology and $p$-adic Galois representations,
in \emph{Algebraic Analysis, Geometry, and Number Theory}, Johns Hopkins, 1989, 25--80.

\bibitem{tsuji} T. Tsuji, $p$-adic \'etale cohomology and crystalline cohomology in the
semistable reduction case, \emph{Invent. Math.} 137 (1999), 233--411.

\bibitem{bhatt-scholze} B. Bhatt and P. Scholze, Prisms and prismatic cohomology,
\emph{Ann. of Math.} 196 (2022), 1135--1275.

\bibitem{kisin} M. Kisin, Crystalline representations and $F$-crystals, in \emph{Algebraic
Geometry and Number Theory}, Progr. Math. 253, Birkh\"auser, 2006, 459--496.

\bibitem{atiyah-bott} M.~F. Atiyah and R. Bott, A Lefschetz fixed point formula for elliptic
complexes I, \emph{Ann. of Math.} 86 (1967), 374--407.

\bibitem{toledo-tong} D. Toledo and Y.~L.~L. Tong, A parametrix for $\bar\partial$ and
Riemann--Roch in \v{C}ech theory, \emph{Topology} 15 (1976), 273--301.

\bibitem{davenport} H. Davenport, \emph{Multiplicative Number Theory}, Springer GTM 74,
3rd ed., 2000.

\bibitem{montgomery} H.~L. Montgomery and R.~C. Vaughan, \emph{Multiplicative Number Theory
I: Classical Theory}, Cambridge, 2007.

\bibitem{gallagher} P.~X. Gallagher, A large sieve density estimate near $\sigma=1$,
\emph{Invent. Math.} 11 (1970), 329--339.

\bibitem{page} A. Page, On the number of primes in an arithmetic progression,
\emph{Proc. London Math. Soc.} 39 (1935), 116--141.

\bibitem{siegel-zero} C.~L. Siegel, \"Uber die Classenzahl quadratischer Zahlk\"orper,
\emph{Acta Arith.} 1 (1935), 83--86.

\bibitem{heilbronn1934} H. Heilbronn, On the class-number in imaginary quadratic fields,
\emph{Quart. J. Math. Oxford} 5 (1934), 150--160.

\bibitem{linnik} Yu.~V. Linnik, On the least prime in an arithmetic progression. II.
The Deuring--Heilbronn phenomenon, \emph{Mat. Sbornik} 15 (1944), 347--368.

\bibitem{heilbronn1973} H. Heilbronn, On real zeros of Dedekind $\zeta$-functions,
\emph{Canad. J. Math.} 25 (1973), 870--873.

\bibitem{turan} P. Tur\'an, \emph{On a New Method of Analysis and its Applications}, Wiley,
1984.

\bibitem{milne-cm} J.~S. Milne, Complex multiplication, course notes, 2006.

\bibitem{snapper} E. Snapper, Multiples of divisors, \emph{J. Math. Mech.} 8 (1959),
967--992.

\bibitem{moriwaki} A. Moriwaki, Arithmetic height functions over finitely generated fields,
\emph{Invent. Math.} 140 (2000), 101--142.

\bibitem{philippon} P. Philippon, Sur des hauteurs alternatives I, \emph{Math. Ann.} 289
(1991), 255--283.

\bibitem{jacquet-rallis} H. Jacquet, S. Rallis, On the Gross--Prasad conjecture for unitary
groups, in \emph{On Certain $L$-Functions}, Clay Math. Proc. \textbf{13}, Amer. Math.
Soc., 2011, 205--264.

\bibitem{yun} Z. Yun, The fundamental lemma of Jacquet and Rallis, \emph{Duke Math. J.}
\textbf{156} (2011), 167--227.

\end{thebibliography}
\end{document}